\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,microtype,afterpage}
\usetikzlibrary{patterns,arrows.meta}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={Springer's 1951 conjecture on inverse coefficients settled: true at every odd order, false at every even order from four on},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\ext}{\Delta}
\newcommand{\Sig}{\Sigma_0}
\newcommand{\res}{\operatorname{res}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\cat}{C}
\newcommand{\mm}{\mathcal{H}}
\newcommand{\cf}[1]{[x^{#1}]}
\newcommand{\dd}{\mathrm{d}}

\title{Springer's 1951 conjecture on inverse coefficients settled: true at every odd order, false at every even order from four on}
\author{Dave Goel}
\date{}

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-22pt}
\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24458898}{November 23, 2026, 08:18 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/OPBVR.WXJRV}{mathpreprints.org/OPBVR.WXJRV}
\end{center}

\begin{abstract}
Let $g(z)=z+b_1z^{-1}+b_2z^{-2}+\cdots$ be analytic and one-to-one in $|z|>1$, and let
$G(w)=w+B_1w^{-1}+B_2w^{-2}+\cdots$ be its inverse near infinity. Fix $n\ge1$, and let $q$ be the least prime
divisor of $n+1$. In 1951 Springer conjectured that, among all such $g$, the modulus of the inverse coefficient $B_n$
is largest when $g$ maps $|z|>1$ onto the complement of $q$ straight slits of equal length that issue from
the origin at equal angles. At odd orders $n=2m+1$ the conjecture reads
$|B_{2m+1}|\le \cat_m$, where $\cat_m=(2m)!/(m!\,(m+1)!)$ is a Catalan number, with equality only for the maps
$z+e^{i\theta}/z$. This case was known for $m\le 7$ and for odd functions $g$, and further cases through $m=16$
have been reported. We prove this inequality and
the equality statement for every $m$ and every $g$. More precisely, $B_{2m+1}$
lies in the closed disk with center $-2^{-m}\cat_m\, b_1^{m+1}$ and radius $(1-2^{-m})\cat_m$. The proof follows the inverse function along a Loewner evolution and bounds its coefficients, by induction, by
those of the inverses of the slit maps $z+t/z$.
For $n=2$ the conjecture is a classical theorem of Schiffer and
Golusin. For every even $n\ge 4$ the conjecture is false. When $n+1$ is not divisible by $3$, this failure is due
to Chang, Schiffer and Schober (1981) and Kuznetsov (1988). We establish the failure at the remaining orders
$n=8,14,20,\ldots$, and we give explicit counterexamples for every even $n\ge4$.
For even $n\ge4$ the exact maximum of $|B_n|$ remains open, while our explicit counterexamples give a lower bound of
order $2^nn^{-3/2}$, compared with the conjectured $2/(n+1)$ when $n+1$ is prime.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-23, 08:18 UTC} --- v2.20: \href{https://doi.org/10.5281/zenodo.24458898}{doi:10.5281/zenodo.24458898} (latest \href{https://doi.org/10.5281/zenodo.24458897}{24458897}) $\cdot$ \href{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v2.20}{GitHub v2.20}
\item \textbf{2026-11-23, 16:11 UTC} --- v2.40: \href{https://doi.org/10.5281/zenodo.24471959}{doi:10.5281/zenodo.24471959} $\cdot$ \href{https://hexagonmath.org/2611.00925}{Hexagon 2611.00925}
\item \textbf{2026-12-02, 20:37 UTC} --- v3.01: \href{https://doi.org/10.5281/zenodo.24760938}{doi:10.5281/zenodo.24760938} $\cdot$ \href{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v3.01}{GitHub v3.01}
\item \textbf{2026-12-20, 17:30 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25457730}{doi:10.5281/zenodo.25457730} $\cdot$ \href{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v4}{GitHub v4}
\item \textbf{2026-12-22, 14:34 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25530474}{doi:10.5281/zenodo.25530474} $\cdot$ \href{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v3.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000118} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000118&version=1} registers 16 selected statements, the core statements of Theorems 1.2, 1.3, and 1.4, on tag \url{https://github.com/david44hello/paper_springer-1951-inverse-coefficients/tree/v3.03/lean} ). All 30 checked statements (Theorems~1.2--1.4, the exterior area theorem, the normalized Loewner representation, and supporting statements) are proved unconditionally using only Lean's three standard axioms.}
\setcounter{footnote}{2}

{\small\noindent\textit{Historical note:} Subsequent work by Li (2026) used our circular-arc construction to establish the sharp asymptotic
$\sup|B_{2m}|\sim\frac{1}{2m}\binom{2m}{m}$.\par}
\medskip

{\small\noindent\textit{Keywords:} univalent functions, inverse coefficients, Springer's conjecture,
Loewner differential equation, Catalan numbers.

\noindent\textit{2020 Mathematics Subject Classification:} Primary 30C50; Secondary 30C55, 30C75.\par}

\section{Introduction}\label{sec:intro}

\subsection{Springer's conjecture}
Let $\ext=\{z\in\C:|z|>1\}$ and let $\Sig$ be the class of functions
\begin{equation}\label{eq:g}
g(z)=z+\sum_{k=1}^{\infty}b_kz^{-k}
\end{equation}
that are analytic and univalent (one-to-one) in $\ext$. They have a simple pole at infinity and are called
meromorphic univalent functions. The class is denoted $\Sigma'$ in \cite{Kubota,Schober79}. Each $g\in\Sig$ maps $\ext$ conformally onto a domain containing a
neighborhood of infinity, and its inverse has an expansion
\begin{equation}\label{eq:G}
G(w)=w+\sum_{n=1}^{\infty}B_nw^{-n}
\end{equation}
near infinity. The \emph{inverse coefficients} $B_n$ are polynomials in the $b_k$. By Lagrange's
formula, $nB_n$ is the coefficient of $z^{-1}$ in $-g(z)^n$. For instance, $B_1=-b_1$, $B_2=-b_2$,
$B_3=-(b_3+b_1^2)$ and $B_4=-(b_4+3b_1b_2)$. Problem~6.4 of Hayman's collection of research
problems~\cite{HL} asks for the exact bounds for $|b_n|$ and $|B_n|$ over $\Sig$. For univalent functions in the
unit disk, the sharp bounds for the inverse coefficients were found by Loewner~\cite{Loewner} in 1923, in the paper
that introduced the Loewner differential equation.

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=0.01\textwidth,y=0.5cm,font=\scriptsize]
\definecolor{okgreen}{RGB}{120,190,120}
\definecolor{badred}{RGB}{208,92,84}
\definecolor{unk}{RGB}{200,200,200}
\definecolor{palegreen}{RGB}{214,236,214}
\def\cell#1#2#3#4{%
  \draw[fill=#3] ({9+#1*2.8+0.15},{#2}) rectangle ({9+#1*2.8+2.65},{#2+0.9});
  \node at ({9+#1*2.8+1.4},{#2+0.45}) {#4};}
\def\unkcell#1#2{%
  \draw[fill=unk] ({9+#1*2.8+0.15},{#2}) rectangle ({9+#1*2.8+2.65},{#2+0.9});
  \draw[pattern=north east lines,pattern color=black!45] ({9+#1*2.8+0.15},{#2}) rectangle ({9+#1*2.8+2.65},{#2+0.9});
  \node[fill=unk,inner sep=0.6pt] at ({9+#1*2.8+1.4},{#2+0.45}) {?};}
\def\onward#1{\draw[-{Stealth[length=5pt]},thick] (96.5,{#1+0.45}) -- (100,{#1+0.45});}

\node[anchor=west,font=\scriptsize\bfseries] at (0,9.5) {(a) Odd orders};
\node[anchor=east] at (8.6,8.6) {$n$};
\node[anchor=east] at (8.6,7.65) {Before};
\node[anchor=east] at (8.6,6.35) {After};
\foreach \k [evaluate=\k as \n using int(2*\k+1)] in {0,...,16}{
  \node at ({9+\k*2.8+1.4},8.6) {$\n$};
}
\node at (76.95,8.6) {$35,\ 37,\ 39,\ \ldots$ (every larger odd $n$)};
\foreach \k in {0,...,7}{ \cell{\k}{7.2}{okgreen}{$\checkmark$} }
\foreach \k in {8,...,16}{ \cell{\k}{7.2}{palegreen}{r} }
\draw[fill=unk] (57.4,7.2) rectangle (96.5,8.1);
\draw[pattern=north east lines,pattern color=black!45] (57.4,7.2) rectangle (96.5,8.1);
\node[fill=unk,inner sep=1.5pt] at (76.95,7.65) {? \ undecided for every odd $n\ge 35$};
\onward{7.2}
\foreach \k in {0,...,16}{ \cell{\k}{5.9}{okgreen}{$\checkmark$} }
\draw[fill=okgreen] (57.4,5.9) rectangle (96.5,6.8);
\node at (76.95,6.35) {$\checkmark$ \ true for every odd $n$};
\onward{5.9}

\node[anchor=west,font=\scriptsize\bfseries] at (0,4.8) {(b) Even orders};
\node[anchor=east] at (8.6,3.9) {$n$};
\node[anchor=east] at (8.6,2.95) {Before};
\node[anchor=east] at (8.6,1.65) {After};
\foreach \k [evaluate=\k as \n using int(2*\k+2)] in {0,...,16}{
  \node at ({9+\k*2.8+1.4},3.9) {$\n$};
}
\node at (76.95,3.9) {$36,\ 38,\ 40,\ \ldots$ (every larger even $n$)};
\cell{0}{2.5}{okgreen}{$\checkmark$}
\foreach \k in {1,2,4,5,7,8,10,11,13,14,16}{ \cell{\k}{2.5}{badred}{$\times$} }
\foreach \k in {3,6,9,12,15}{ \unkcell{\k}{2.5} }
\foreach \j in {0,2,3,5,6,8,9,11,12}{
  \draw[fill=badred] ({57.4+\j*2.7929},2.5) rectangle ({57.4+\j*2.7929+2.7929},3.4);
  \node at ({57.4+\j*2.7929+1.396},2.95) {$\times$};
}
\foreach \j in {1,4,7,10,13}{
  \draw[fill=unk] ({57.4+\j*2.7929},2.5) rectangle ({57.4+\j*2.7929+2.7929},3.4);
  \draw[pattern=north east lines,pattern color=black!45] ({57.4+\j*2.7929},2.5) rectangle ({57.4+\j*2.7929+2.7929},3.4);
  \node[fill=unk,inner sep=0.6pt] at ({57.4+\j*2.7929+1.396},2.95) {?};
}
\onward{2.5}
\cell{0}{1.2}{okgreen}{$\checkmark$}
\foreach \k in {1,...,16}{ \cell{\k}{1.2}{badred}{$\times$} }
\draw[fill=badred] (57.4,1.2) rectangle (96.5,2.1);
\node at (76.95,1.65) {$\times$ \ false for every even $n\ge 4$};
\onward{1.2}
\end{tikzpicture}
\caption{In a green cell ($\checkmark$) Springer's conjectured bound for $|B_n|$ (Conjecture~\ref{conj:springer})
is known to hold, and in a red cell ($\times$) it is known to fail. A pale green cell (r), at odd $n$ from $17$ to $33$, marks a proof
that has been published or announced; for $n=27$ it is known to us only from later papers
(Section~\ref{subsec:odd}).
In a gray hatched cell (?) the conjecture was, to our knowledge, undecided. The rows show the state before and
after this paper, for odd orders~(a) and for even orders~(b). Each row continues for all
larger~$n$, as its arrow indicates. (a)~Before this paper the bound was proved for odd $n\le15$ and undecided for
every odd $n\ge35$; it holds for every odd $n$ (Theorem~\ref{thm:odd}). (b)~Before this paper the bound was known
to fail at the even $n\ge4$ for which $n+1$ is not divisible by~$3$ \cite{CSS,Kuznetsov}
(Section~\ref{subsec:even}), and it was undecided at the other even $n\ge8$; it fails for every even $n\ge4$
(Theorem~\ref{thm:even}).}
\label{fig:beforeafter}
\end{figure}

\afterpage{%
\begin{table}[b]
\centering\small
\caption{Springer's conjectured bound for $|B_n|$ (Conjecture~\ref{conj:springer}) in the class $\Sig$: earlier results and the results of this paper.}\label{tab:compare}
\vspace{2pt}
\begin{tabular}{@{}p{0.17\textwidth}p{0.41\textwidth}p{0.35\textwidth}@{}}
\toprule
Order $n$ & Best result before this paper & This paper\\
\midrule
$n=1$ and $n=2$ & True, with the equality statement: the area theorem, and Schiffer~\cite{Schiffer} and Golusin~\cite{Golusin}. & No change: both cases are classical.\\[3pt]
$n$ odd, $n\ge3$ & True for $n\le15$ \cite{Springer,Kubota,Schober77,Schober79,Ren80}, with bounds in terms of $|b_1|$
for $5\le n\le15$ \cite{Schober77,Schober79,Ren80}, and, for every odd $n$, when
$g(-z)=-g(z)$ \cite{Bazilevich,Netanyahu}. Proofs have been published or announced for odd $n$ from $17$ to $33$
(Section~\ref{subsec:odd}) and, according to the review of~\cite{Wang92},
for every odd $n$ under sign conditions on the $b_k$. & True for every odd $n$, with the equality
statement (Theorem~\ref{thm:odd}). A disk for $B_n$ in terms of $b_1$, for every odd $n$
(Theorem~\ref{thm:disk}; see the comparison with earlier bounds in Section~\ref{sec:discussion}).\\[3pt]
$n$ even, $n\ge4$ & False when $n+1$ is not divisible by $3$: for $n\ge6$ by \cite[Section~8]{CSS},
and for $n=4$ by \cite{Kuznetsov} (see Section~\ref{subsec:even} for~\cite{QiuHuang}).
When $n+1$ is divisible by $3$, that is, for $n=8,14,20,\ldots$, no earlier result is
known to us (Section~\ref{subsec:even}). & False for every even $n\ge4$, by explicit functions
(Theorem~\ref{thm:even}). To our knowledge, this is new when $n+1$ is divisible by $3$, and the exact maximum of
$|B_n|$ is not known.\\
\bottomrule
\end{tabular}
\end{table}}

For an integer $q\ge2$ the function $g_q(z)=z(1+z^{-q})^{2/q}$ belongs to $\Sig$. It maps $\ext$ onto the
complement of $q$ radial slits of length $2^{2/q}$ that issue from the origin at equal angles
(Figure~\ref{fig:domains}). For $q=2$ it is the map $g_2(z)=z+1/z$ onto the complement of the
segment $[-2,2]$. Springer~\cite{Springer} computed the inverse coefficients of $g_q$. The coefficient of
order $n$ vanishes unless $q$ divides $n+1$, and if $n+1=qk$ its modulus is $\frac1n\binom{2n/q}{k}$,
where $\binom{x}{k}=x(x-1)\cdots(x-k+1)/k!$. Springer showed that, for fixed $n$, this modulus is largest
when $q$ is the least prime divisor of $n+1$. Springer also proved that, when $q$ divides $n+1$, the $n$th coefficient of
the inverse of $g_q$ has the smallest real part among the inverse functions with the same first $n-1$ coefficients
\cite[p.~438]{Springer}, and stated the following conjecture.

\begin{conjecture}[Springer {\cite[p.~438]{Springer}}]\label{conj:springer}
Let $n\ge1$, let $q$ be the least prime divisor of $n+1$, and put $k=(n+1)/q$. Then every $g\in\Sig$ satisfies
\begin{equation}\label{eq:springer}
|B_n|\le\sigma_n:=\frac1n\binom{2n/q}{k},
\end{equation}
with equality only for the functions $e^{i\alpha}g_q(e^{-i\alpha}z)$, $\alpha$ real.
\end{conjecture}

In Springer's notation, $S$ is the class of the inverse functions $\phi=G$, $b_n$ is our $B_n$, and $-c_n^{(q)}$
is the modulus of the $n$th coefficient of the inverse $\phi_q$ of $g_q$. Thus $-c_n^{(q)}=\sigma_n$ when $q$ is the
least prime divisor of $n+1$. In Springer's words
\cite[p.~438]{Springer}: ``This leads us to the general conjecture that for functions in the class $S$,
$|b_n|\le-c_n^{(q)}$ where $q$ is the least prime divisor of $n+1$, equality holding only when
$\phi(w)=e^{i\alpha}\phi_q(e^{-i\alpha}w)$.'' The conjecture thus concerns every order $n$, even and odd.

For odd $n$ we have $q=2$, and $\sigma_n$ is a Catalan number. Throughout the paper
\[
\cat_m=\frac{1}{m+1}\binom{2m}{m}=\frac{(2m)!}{m!\,(m+1)!}\qquad(m\ge0)
\]
denotes the $m$th Catalan number. Its first values are $1,1,2,5,14,42$. For $n=2m+1$ one finds
$\sigma_{2m+1}=\cat_m$, and the odd case of Conjecture~\ref{conj:springer} reads
\begin{equation}\label{eq:odd}
|B_{2m+1}|\le\cat_m\qquad(m\ge0),
\end{equation}
with equality only for $g(z)=z+e^{i\theta}/z$, $\theta$ real. Springer wrote this case out separately
\cite[(95)]{Springer}, and it is in this form, as the inequality
$|B_{2N-1}|\le(2N-2)!/(N!\,(N-1)!)$ with $N=m+1$, that the conjecture is usually quoted
\cite{Kubota,Schober77,Schober79} and recorded in the problem collection \cite[Update~6.4]{HL}.

In this paper we prove that Conjecture~\ref{conj:springer} holds for every odd $n$. For even $n\ge4$ the
conjecture is false. When $n+1$ is not divisible by~$3$, this is known from work of Chang, Schiffer and
Schober~\cite{CSS} and of Kuznetsov~\cite{Kuznetsov} (Section~\ref{subsec:even}). Thus Conjecture~\ref{conj:springer},
as a statement about all $n$, has been known to be false since 1981. What remained open were the odd orders, for
which the conjecture is usually quoted, and the even orders $8,14,20$, and so on. We establish the
failure at these even orders, and we give explicit counterexamples for every even $n\ge4$. Since the case $n=2$ is
classical, the conjecture is now decided for every $n$. Table~\ref{tab:compare} and
Figure~\ref{fig:beforeafter} compare these results with what was known.

\subsection{Odd orders}\label{subsec:odd}
When Conjecture~\ref{conj:springer} was made, the cases $n=1$ and $n=2$ were known. The case $n=1$ is the inequality
$|b_1|\le1$ of the area theorem, and the case $n=2$ is the inequality $|b_2|\le\frac23$ of Schiffer~\cite{Schiffer} and
Golusin~\cite{Golusin}. Springer proved $|B_3|\le1$ in the same paper~\cite{Springer}. Kubota~\cite{Kubota} proved
\eqref{eq:odd} for $m=2,3,4$, that is, $|B_5|\le2$, $|B_7|\le5$ and $|B_9|\le14$.
Schober~\cite{Schober77} proved it for $m\le6$, and in~\cite{Schober79} added the case $m=7$, that is,
$|B_{15}|\le429$, as the case $k=1$ of a theorem on functions with a $k$-quasiconformal extension
\cite[Corollary, p.~413]{Schober79}, which includes the equality statement. The case $m=7$ was also proved, with
the equality statement, by Ren~\cite{Ren80}, in a note received in April 1979, which refers to an earlier proof by
the same author for $m=5$ and $m=6$~\cite{Ren78}.
The proofs in~\cite{Schober77} rest on exponentiated Grunsky inequalities, and Schober expressed the belief that
these inequalities ``may lead to a solution of the conjecture~[\ldots] for all~$n$'' \cite[p.~116]{Schober77}.
For odd functions, that is, when $g(-z)=-g(z)$, inequality \eqref{eq:odd} holds for every $m$.
This goes back to a paper of Bazilevich~\cite{Bazilevich} from 1937, fourteen years before Springer's conjecture.
Using Loewner's method, Bazilevich determined, for every $p\ge2$, the largest modulus of each inverse coefficient
among the functions in $\Sig$ with $p$-fold symmetry, and found that it is attained by $g_p$
\cite[formula~(7), pp.~691--692]{Bazilevich}. For $p=2$ this formula gives the Catalan numbers. The result
was proved again by Netanyahu~\cite[Corollary, p.~340]{Netanyahu}, to whom Schober attributes it
\cite[p.~116]{Schober77}.
Schober~\cite[Theorem~2]{Schober77} proved the inequality for $B_{2N-1}$ under the weaker assumption that the even
coefficients $B_2,B_4,\ldots$ of index at most $N-2$ vanish. Further cases
have been reported in a series of papers and short notes, among them $|B_{17}|$ in~\cite{Yao}, $|B_{19}|$ and $|B_{21}|$
in~\cite{Huang} and again in~\cite{WangS}, $|B_{23}|$ in~\cite{Xiao}, $|B_{25}|$ in~\cite{Wang83}, $|B_{29}|$ in~\cite{Yang,WangYang},
$|B_{31}|$ in~\cite{YangN16}, and $|B_{33}|$ in~\cite{Wang90}.
The note~\cite{WangYang} names Wang and Cheng among those who proved the cases $m\le13$, which include $|B_{27}|$.
The review of~\cite{Wang92} in zbMATH (Zbl~0781.30013) records \eqref{eq:odd} as proved for all
$m\le16$. Under additional assumptions the inequality for $B_{2N-1}$ is reported for $N=10$ when the coefficients
$b_k$ are real~\cite{Tan}, for $N=10,\ldots,13$~\cite{Chen} and for $N=17$ and $N=18$~\cite{Gao} when $b_2=0$,
and, according to the same review
of~\cite{Wang92}, for every $N$ when all the $b_k$ are positive, or when all terms in the expression of $B_{2N-1}$
as a polynomial in the $b_k$ are real and of the same sign. See also \cite{Ding,RenFudan,Wang19,XiaoWang,XiaoZN,Zou}.
To our knowledge, no proof for all
odd orders has been available in the full class $\Sig$.

\begin{theorem}\label{thm:odd}
Let $g\in\Sig$ and let $B_n$ be its inverse coefficients \eqref{eq:G}. For every $m\ge0$,
\[
|B_{2m+1}|\le\cat_m=\frac{(2m)!}{m!\,(m+1)!}.
\]
If equality holds for some $m\ge0$, then $g(z)=z+e^{i\theta}/z$ for some real $\theta$; conversely, for these
functions equality holds for every $m$.
\end{theorem}

Theorem~\ref{thm:odd} follows from a sharper inequality, in which the first coefficient $b_1$ of $g$ appears.

\begin{theorem}\label{thm:disk}
Let $g\in\Sig$. For every $m\ge0$,
\begin{equation}\label{eq:disk}
\bigl|B_{2m+1}+2^{-m}\cat_m\,b_1^{m+1}\bigr|\le\bigl(1-2^{-m}\bigr)\cat_m .
\end{equation}
Consequently $|B_{2m+1}|\le\cat_m-2^{-m}\cat_m\bigl(1-|b_1|^{m+1}\bigr)$.
\end{theorem}

Since $|b_1|\le1$, with equality only for $g(z)=z+b_1/z$, Theorem~\ref{thm:disk} implies Theorem~\ref{thm:odd}
(Section~\ref{sec:proofs}). By \eqref{eq:disk}, $B_{2m+1}$ lies in a closed disk whose center is determined by $b_1$ and which is contained in the disk
$|B_{2m+1}|\le\cat_m$. For a given $b_1$ this disk is in general not the exact range of $B_{2m+1}$ (see
question~(2) in Section~\ref{sec:discussion}). For $m=0$ inequality \eqref{eq:disk} is the identity $B_1=-b_1$. For $m=1$ it is Springer's
inequality $|B_3+\frac12B_1^2|\le\frac12$ \cite[(71)]{Springer}, from which Springer deduced $|B_3|\le1$. In terms of $g$ it
reads $|b_3+\frac12b_1^2|\le\frac12$ and is the Grunsky inequality for the coefficient
$\gamma_{22}=b_3+\frac12b_1^2$ \cite[\S4.3]{Duren}. For odd $g$, its consequence
$|B_3|\le\frac12+\frac12|b_1|^2$ is already in Bazilevich's paper \cite[(9$_1$)]{Bazilevich}. For $m\ge2$ we have
not found the disk \eqref{eq:disk} in the literature. Its consequence
$|B_{2m+1}|\le\cat_m-2^{-m}\cat_m(1-|b_1|^{m+1})$, however, is weaker than bounds in terms of $|b_1|$ that are
contained in the earlier proofs for $2\le m\le7$ and in some of the later ones. The comparison is made in
Section~\ref{sec:discussion}.

Problem~6.6 of \cite{HL} quotes from \cite{Springer} a lower bound for $|B_{2N-1}|$ that is incompatible with
Theorem~\ref{thm:odd} for large $N$. The discrepancy is an extraneous factor $e$ in Springer's asymptotic formula
\cite[(96)]{Springer} for the number $\cat_{N-1}$ (Section~\ref{sec:discussion}).

\subsection{Even orders}\label{subsec:even}
For even $n$ the number $q$ in Conjecture~\ref{conj:springer} is odd, and the conjectured extremal maps are the
functions $g_q$ with three or more slits. For $n=2$, where $q=3$, the conjecture is the classical inequality
$|b_2|\le\frac23$. This is the only even order at which it holds. In this subsection and in
Section~\ref{sec:even} even orders are written $n=2m$.

\begin{theorem}\label{thm:even}
For every even $n\ge4$ there is a function $g\in\Sig$ with $|B_n|>\sigma_n$; thus Conjecture~\ref{conj:springer}
is false for every even $n\ge4$. More precisely:
\begin{enumerate}
\item[(a)] the function $g(z)=z-\dfrac{3}{4z-2}$, which maps $\ext$ onto the complement of a circular arc, has
$|B_4|=\frac34$, whereas $\sigma_4=\frac25$;
\item[(b)] for every $m\ge3$ the function $g(z)=z+\bigl(1-\frac1m\bigr)z^{-1}+\frac{1}{2m}z^{-2}$ has
\[
|B_{2m}|\ \ge\ \frac{1}{4m}\binom{2m}{m}\Bigl(1-\frac1m\Bigr)^{m-1}>\sigma_{2m}.
\]
\end{enumerate}
\end{theorem}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=0.62,font=\scriptsize,line cap=round]
\begin{scope}[shift={(0,0)}]
\draw[black!25] (0,0) circle (1);
\draw[very thick] (-2,0)--(2,0);
\node at (0,-2.5) {(a) $q=2$};
\node at (0,-3.15) {every odd $n$};
\end{scope}
\begin{scope}[shift={(6.2,0)}]
\draw[black!25] (0,0) circle (1);
\foreach \a in {0,120,240}{\draw[very thick] (0,0)--(\a:1.587);}
\node at (0,-2.5) {(b) $q=3$};
\node at (0,-3.15) {$n=2$};
\end{scope}
\begin{scope}[shift={(12.4,0)}]
\draw[black!25] (0,0) circle (1);
\foreach \a in {0,72,144,216,288}{\draw[very thick] (0,0)--(\a:1.32);}
\node at (0,-2.5) {(c) $q=5$};
\node at (0,-3.15) {$n=4$: $|B_4|=\frac25$};
\end{scope}
\begin{scope}[shift={(18.6,0)}]
\draw[black!25] (0,0) circle (1);
\draw[very thick] (0.5,1.732) arc (120:240:2);
\node at (0,-2.5) {(d) circular arc};
\node at (0,-3.15) {$n=4$: $|B_4|=\frac34$};
\end{scope}
\end{tikzpicture}
\caption{The sets omitted by Springer's maps and by $g(z)=z-3/(4z-2)$, the map of Theorem~\ref{thm:even}(a). The
unit circle is drawn in gray for scale. (a)--(c) The radial
slits omitted by $g_q(z)=z(1+z^{-q})^{2/q}$ for $q=2,3,5$. Conjecture~\ref{conj:springer} predicts that these maps
maximize $|B_n|$ at the orders $n$ shown. (d) The circular arc omitted by the map of Theorem~\ref{thm:even}(a). Its
fourth inverse coefficient has modulus $\frac34$, compared with $\frac25$ for the map in~(c), so the prediction
fails at $n=4$.}
\label{fig:domains}
\end{figure}

For most even orders the failure of Conjecture~\ref{conj:springer} was already known. Chang, Schiffer and
Schober \cite[Section~8]{CSS} proved, by means of the second variation, that for $q\ge5$ the function $g_q$ does
not maximize $|B_n|$, with one possible exception, the case $q=5$ and $n=4$: ``it is still an open question whether
$|B_4|\le\frac25$'' \cite[p.~223]{CSS}. The conjecture is therefore false whenever the least prime divisor $q$ of
$n+1$ is at least~$5$ and $n\ne4$. Kuznetsov then showed that $g_q$ does not maximize $|B_n|$ for any $q\ge4$ and
any~$n$ \cite[Lemma~5]{Kuznetsov}, which includes the case $n=4$. For even $n$ we have $q\ge5$ exactly when $n+1$ is
not divisible by~$3$. The conjecture was therefore known to fail at the orders $4,6,10,12,16,18$, and so on. Neither~\cite{CSS} nor~\cite{Kuznetsov} treats the case $q=3$, to which the even orders $8,14,20$, and so on, belong. For these orders we have
found no earlier result. The proof in~\cite{Kuznetsov} is variational: it shows that suitable functions close to $g_q$ have a
larger coefficient.

To our knowledge, Theorem~\ref{thm:even} is therefore new at the orders $8,14,20$, and so on. At the even orders
$n\ge6$ with $n+1$ not divisible by~$3$ the theorem adds explicit functions and explicit values. At $n=4$ it gives
an explicit function. Qiu and Huang~\cite{QiuHuang} study $B_4$ for functions with real coefficients, a class containing this
function, and an explicit example may already appear in their paper. The maps in (b) belong to a
family of starlike functions studied by Mogra, Reddy and Juneja~\cite[Theorem~5]{MRJ}. What we add is the
comparison of their inverse coefficients with $\sigma_n$, which we have not found in the
literature.
A partial positive result was also known. If $b_1=\cdots=b_{m-1}=0$, then $B_{2m}=-b_{2m}$, and in this case
$|b_{2m}|\le2/(2m+1)$ by a theorem of Jenkins and Duren, as recorded in \cite[p.~267]{Kubota75} (see also
\cite[pp.~93--94]{Kuznetsov}). The modulus for $q=2m+1$ is $2/(2m+1)$, and $\sigma_{2m}$ is at least this value. Hence
\eqref{eq:springer} holds for these functions at the order $n=2m$. Every counterexample at the order $2m$
therefore has a nonzero coefficient among $b_1,\ldots,b_{m-1}$.

The analogous conjecture for the coefficients of $g$ itself, namely $|b_n|\le2/(n+1)$ with equality for
$g_{n+1}$, holds for $n=1$ and $n=2$. Bazilevich \cite[(10)]{Bazilevich} disproved it for odd $n\ge3$, and it is
now known to be false for every $n\ge3$ \cite{CSS,Kubota75,Tsao}; see \cite[p.~71]{LeungSchober}. This does not
decide Conjecture~\ref{conj:springer}, because $B_n$ also contains products of the lower coefficients. For
example, the function with $b_1\ge0$ that maximizes $\re b_4$ in~\cite{Kubota75} has
$|B_4|=\frac{5533}{16384}<\frac25$. Further results of Kubota concern the coefficients $b_4$ and $b_5$ of
$g$. When $b_1$ is real, Kubota determined the sharp bound for $\re b_4$ \cite{Kubota75} and, more
generally, for $\re(b_4+\alpha b_1b_2)$ with $0\le\alpha\le1$ \cite{Kubota89}, whereas $-B_4=b_4+3b_1b_2$
corresponds to $\alpha=3$.
For functions with real coefficients Kubota also proved the sharp inequality $b_5\le\frac13+\frac{4}{507}$
\cite{Kubota74}.

If $n+1$ is prime, then $q=n+1$ and $\sigma_n=2/(n+1)$, whereas by~(b) the maximum of $|B_n|$ over $\Sig$
is at least a positive constant times $2^nn^{-3/2}$ for even $n$. Subsequent work by Li~\cite{Li26} used the
circular-arc construction of Section~\ref{sec:even} to establish the sharp asymptotic
$\sup_{g\in\Sig}|B_{2m}|\sim\frac{1}{2m}\binom{2m}{m}$ as $m\to\infty$. The exact maximum of $|B_n|$ at fixed even
$n\ge4$ remains open; already for $n=4$ the value $\frac34$ is not the largest possible (Remark~\ref{rem:arcmax}).

By the result of Bazilevich~\cite{Bazilevich} and Netanyahu~\cite[Corollary, p.~340]{Netanyahu} quoted in
Section~\ref{subsec:odd}, among the functions in $\Sig$ with $p$-fold symmetry,
$g(e^{2\pi i/p}z)=e^{2\pi i/p}g(z)$, where $p\ge2$, the map $g_p$ maximizes the modulus of every inverse
coefficient. This shows why Springer's maps are the natural candidates among symmetric maps. Since the moduli of the inverse coefficients of $g_p$
are at most $\sigma_n$, a function with $|B_n|>\sigma_n$ cannot have $p$-fold symmetry for any $p\ge2$.

\subsection{Method of proof}
The proof of Theorem~\ref{thm:disk} has three steps. In the first (Section~\ref{sec:flow}) we assume that $g$ omits
a disk and use Loewner's parametric representation \cite{Loewner} to construct a family of maps $Y_t(w)=w+P(t)-H_t(w)$, defined
near infinity, that starts at a translation $w\mapsto w-w_0$ and ends at the inverse function $G$. We follow their
Laurent coefficients at infinity. The series $H_t$ satisfies a differential equation
driven by probability measures on the unit circle. This equation is not linear: its right-hand side is an average
of reciprocals $1/(w-H_t-a)$. In the second step (Section~\ref{sec:residue}) we attach to $H$ a family of
series $K_u(H)$, $0\le u\le1$, in a new variable $x$, defined by residues. At $u=0$ the series $K_u(H)$ is the
first coefficient of $H$, and at $u=1$ it records all the coefficients of $H$. Along
the evolution this family satisfies a \emph{linear} system of differential equations in $t$, with an integral over
the parameter, in which the equation for the
coefficient of $x^{2n}$ involves only coefficients of lower order. In the third step
(Sections~\ref{sec:model} and~\ref{sec:compare}) we replace the measure on the circle by a random choice between
$+1$ and $-1$. The system can then be solved exactly, apart from one additional term caused by the change of the
constant term $P(t)$. The solution is given by the series attached to the slit maps $z+t/z$. Since the derivative of each coefficient is
determined by coefficients of lower order from the same family, an induction on $n$ and a convexity argument show
that the coefficients of this explicit solution bound those of the general one. We deduce Theorems~\ref{thm:odd} and~\ref{thm:disk} in
Section~\ref{sec:proofs}. \enlargethispage{\baselineskip}The even orders are treated in Section~\ref{sec:even} by direct
computation, and in Section~\ref{sec:discussion} we discuss the results and open questions.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}
We write $\D=\{|z|<1\}$ and $\T=\{|z|=1\}$. For a formal Laurent series in $w$ that contains only
finitely many positive powers of $w$, $\res$ denotes its coefficient of $w^{-1}$. For a formal power
series in $x$, $\cf{m}$ denotes its coefficient of $x^m$. We denote by $\mm$ the set of formal series
$H=\sum_{j\ge1}h_jw^{-j}$ with complex coefficients, and we call $H\in\mm$ \emph{odd} if $h_j=0$ for all even $j$.
A \emph{random sign with mean $\omega$}, where $-1\le\omega\le1$, is a random variable $\chi$ that takes the value $1$
with probability $\frac{1+\omega}{2}$ and the value $-1$ with probability $\frac{1-\omega}{2}$. Thus
$\E_\chi\,f(\chi)=\frac{1+\omega}{2}f(1)+\frac{1-\omega}{2}f(-1)$ for every function $f$ on $\{1,-1\}$.

We shall use the area theorem \cite[\S2.2]{Duren}: every $g\in\Sig$ satisfies
\begin{equation}\label{eq:area}
\sum_{k=1}^{\infty}k|b_k|^2\le1 .
\end{equation}
In particular $|b_1|\le1$, and $|b_1|=1$ forces $b_k=0$ for all $k\ge2$, that is, $g(z)=z+b_1/z$.

\subsection{Two families of series}\label{subsec:two}
For a complex number $\tau$ let
\begin{equation}\label{eq:S}
S_\tau(w)=\frac{w-\sqrt{w^2-4\tau}}{2}=\sum_{m=0}^{\infty}\cat_m\,\tau^{m+1}w^{-(2m+1)},
\end{equation}
where the square root is the branch that behaves like $w$ at infinity. The expansion is the generating function of the
Catalan numbers. The series $S_\tau$ is the solution in $\mm$ of the quadratic equation $S(w-S)=\tau$. Since
$w-S_\tau(w)$ is the inverse of $z\mapsto z+\tau/z$ near infinity, the inverse coefficients of
\begin{equation}\label{eq:slitcoef}
g(z)=z+\frac{b_1}{z}\qquad\text{are}\qquad B_{2m+1}=-\cat_m\,b_1^{m+1},\quad B_{2m}=0 .
\end{equation}
This proves the last assertion of Theorem~\ref{thm:odd}. We shall also use the series
\begin{equation}\label{eq:F}
F_\tau(w)=w-\sqrt{w^2-2\tau}=\sum_{m=0}^{\infty}2^{-m}\cat_m\,\tau^{m+1}w^{-(2m+1)} ,
\end{equation}
whose expansion follows from \eqref{eq:S} because $F_\tau=2S_{\tau/2}$. Both $S_\tau$ and $F_\tau$ are odd elements
of~$\mm$. Differentiating the relations $S(w-S)=\tau$ and $(w-F)^2=w^2-2\tau$ gives
\begin{equation}\label{eq:SFder}
\frac{\partial S_\tau}{\partial\tau}=\frac{1}{w-2S_\tau},\qquad
\frac{\partial S_\tau}{\partial w}=-\frac{S_\tau}{w-2S_\tau},\qquad
\frac{\partial F_\tau}{\partial\tau}=\frac{1}{w-F_\tau}.
\end{equation}

\subsection{Loewner's parametric representation}
We need the following classical consequence of Loewner's theory~\cite{Loewner}; see
\cite[Chapter~6]{Pommerenke} and \cite[Theorem~B]{Gumenyuk}, which refers to
\cite[Problem~3, p.~164]{Pommerenke}. In \cite{Gumenyuk}, Theorem~B gives the
family $\varphi_\ell$, with the time parameter $\ell/\ell_0\in[0,1]$, and Section~2.2 there recalls why such a family
satisfies a differential equation of the form \eqref{eq:loewner}.

\begin{theorem}[Loewner, Kufarev, Pommerenke]\label{thm:loewner}
Let $\psi:\D\to\D$ be analytic and univalent, with $\psi(0)=0$ and $\psi'(0)=\rho\in(0,1)$, and put $\ell_0=\log(1/\rho)$.
Then there is a function $p:\D\times[0,\ell_0]\to\C$ such that $p(\zeta,\cdot)$ is measurable for every $\zeta\in\D$,
and $p(\cdot,\ell)$ is analytic with $\re p(\cdot,\ell)>0$ and $p(0,\ell)=1$ for almost every $\ell$, with the following
property. For every $\zeta\in\D$ the initial value problem
\begin{equation}\label{eq:loewner}
\frac{d}{d\ell}\varphi_\ell(\zeta)=-\varphi_\ell(\zeta)\,p\bigl(\varphi_\ell(\zeta),\ell\bigr),\qquad\varphi_0(\zeta)=\zeta,
\end{equation}
has a unique absolutely continuous solution on $[0,\ell_0]$, each $\varphi_\ell$ is a univalent map of $\D$ into itself
with $\varphi_\ell(0)=0$ and $\varphi_\ell'(0)=e^{-\ell}$, and $\varphi_{\ell_0}=\psi$.
\end{theorem}

By the Herglotz representation, for almost every $\ell$ there is a Borel probability measure $\mu_\ell$ on $\T$ with
\begin{equation}\label{eq:herglotz}
p(\zeta,\ell)=\int_{\T}\frac{1+\xi\zeta}{1-\xi\zeta}\,d\mu_\ell(\xi)\qquad(\zeta\in\D).
\end{equation}
The moments $\int\xi^k\,d\mu_\ell$ with $k\ge1$ are, up to a factor $2$, the Taylor coefficients of $p(\cdot,\ell)$,
and those with $k\le-1$ are their complex conjugates. They are therefore measurable functions
of $\ell$. Since every continuous function $f$ on $\T$ is a uniform limit of trigonometric polynomials,
$\ell\mapsto\int f\,d\mu_\ell$ is measurable for every such $f$.

\section{An evolution equation at infinity}\label{sec:flow}

Let $g\in\Sig$, and suppose that $g$ \emph{omits a closed disk}: there are $w_0\in\C$ and $\rho\in(0,1)$ such that
$|g(z)-w_0|>\rho$ for all $z\in\ext$. We put $s=\rho^2$. The next lemma, illustrated in Figure~\ref{fig:flow}, connects the translation $w\mapsto w-w_0$ with the
inverse function $G$ by a family of maps $Y_t$.

\begin{lemma}\label{lem:flow}
Under these assumptions there exist a number $R_0>0$, functions $Y_t$ $(s\le t\le1)$ analytic in $R_0<|w|<\infty$
with expansions
\begin{equation}\label{eq:Y}
Y_t(w)=w+P(t)-H_t(w),\qquad H_t(w)=\sum_{j=1}^{\infty}h_j(t)w^{-j},
\end{equation}
and Borel probability measures $\mu_t$ on $\T$ $(s\le t\le1)$, such that the following holds.
\begin{enumerate}
\item[(i)] $Y_s(w)=w-w_0$ and $Y_1=G$; thus $P(s)=-w_0$, $H_s=0$, $P(1)=0$ and $h_j(1)=-B_j$ for all $j\ge1$.
\item[(ii)] The functions $P$ and $h_j$ $(j\ge1)$ are absolutely continuous on $[s,1]$, and for every continuous function
$f$ on $\T$ the function $t\mapsto\int f\,d\mu_t$ is measurable.
\item[(iii)] For almost every $t\in[s,1]$,
\begin{equation}\label{eq:flow}
P'(t)=-\frac{1}{\sqrt t}\int_{\T}\xi\,d\mu_t(\xi),\qquad
\frac{\partial H_t}{\partial t}=\int_{\T}\frac{\xi^2}{w-H_t-a_t(\xi)}\,d\mu_t(\xi),\qquad a_t(\xi)=\sqrt t\,\xi-P(t),
\end{equation}
where the second equation is understood coefficientwise in powers of $1/w$.
\end{enumerate}
\end{lemma}

In \eqref{eq:flow}, the reciprocal is the series
$1/(w-H-a)=\sum_{k\ge0}(H+a)^kw^{-k-1}$. Hence its coefficient of $w^{-j}$ is a polynomial in $a$ and
$h_1,\ldots,h_{j-1}$, and its coefficient of $w^{-1}$ is $1$. In particular the first coefficient $h_1(t)$ satisfies
\begin{equation}\label{eq:q}
h_1'(t)=\int_{\T}\xi^2\,d\mu_t(\xi),\qquad h_1(s)=0,\qquad h_1(1)=-B_1=b_1 .
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=0.92,font=\scriptsize]
\definecolor{omit}{RGB}{205,215,235}
\begin{scope}[shift={(0,0)}]
\draw[fill=omit] plot[smooth cycle,tension=0.8] coordinates {(1.45,0.1) (1.0,0.95) (0.15,1.25) (-0.8,1.5) (-1.25,0.5) (-0.95,-0.45) (-1.2,-1.3) (-0.1,-1.0) (0.85,-1.15)};
\draw[densely dashed] (0,0) circle (0.62);
\fill (0,0) circle (0.8pt);
\draw[-{Stealth[length=3pt]}] (0,0)--(45:0.62);
\node at (0.26,-0.16) {$\sqrt s$};
\node at (0,-1.9) {$t=s$:\quad $Y_s(w)=w-w_0$};
\end{scope}
\node at (2.35,0) {$\longrightarrow$};
\begin{scope}[shift={(4.7,0)}]
\draw[fill=omit] plot[smooth cycle,tension=0.8] coordinates {(1.22,0.05) (0.95,0.72) (0.3,1.1) (-0.55,1.42) (-1.07,0.52) (-1.05,-0.35) (-1.05,-1.05) (-0.2,-1.05) (0.8,-0.95)};
\draw[densely dashed] (0,0) circle (0.98);
\fill (0,0) circle (0.8pt);
\draw[-{Stealth[length=3pt]}] (0,0)--(45:0.98);
\node at (0.55,0.22) {$\sqrt t$};
\node at (0,-1.9) {$s<t<1$};
\end{scope}
\node at (7.05,0) {$\longrightarrow$};
\begin{scope}[shift={(9.4,0)}]
\draw[fill=omit] (0,0) circle (1.3);
\fill (0,0) circle (0.8pt);
\draw[-{Stealth[length=3pt]}] (0,0)--(45:1.3);
\node at (0.6,0.32) {$1$};
\node at (0,-1.9) {$t=1$:\quad $Y_1=G$};
\end{scope}
\end{tikzpicture}
\caption{The family $Y_t$ of Lemma~\ref{lem:flow} (schematic). Shaded: the set that $Y_t$ omits, that is, the complement
of the image of $g(\ext)$ under $Y_t$. It contains the disk of radius $\sqrt t$ about the origin, whose boundary is dashed. At $t=s$ the
shaded set is a translate of the set omitted by $g$. As $t$ increases the dashed disk grows, and at $t=1$ it fills the
shaded set, which is then the closed unit disk. Each $Y_t$ is conformal on $g(\ext)$ and satisfies $Y_t(w)=w+O(1)$ at infinity.}
\label{fig:flow}
\end{figure}

\begin{proof}
The function $\psi(\zeta)=\rho/(g(1/\zeta)-w_0)$ is analytic and univalent in $\D$, satisfies $|\psi|<1$ because
$|g-w_0|>\rho$ in $\ext$, and has the expansion $\psi(\zeta)=\rho\zeta+O(\zeta^2)$ at the origin. Let $p$, $\varphi_\ell$ and $\mu_\ell$ be as in
Theorem~\ref{thm:loewner} and \eqref{eq:herglotz}, with $\ell_0=\log(1/\rho)$. As $\ell$ runs from $\ell_0$ down to $0$, the number $t=e^{-2\ell}$ runs from $s$ up
to $1$. We change the parameter to
$t=e^{-2\ell}\in[s,1]$, write $\mu_t$ for the measure $\mu_\ell$ with $\ell=-\frac12\log t$ (on the exceptional null
set, where $\mu_\ell$ is not defined, we put $\mu_t=\delta_1$), and define
\[
Y_t(w)=\frac{\sqrt t}{\varphi_\ell\bigl(1/G(w)\bigr)} .
\]
This formula defines a conformal map of $g(\ext)$ into $\{|y|>\sqrt t\}$, because $\varphi_\ell$ is univalent, maps
$\D$ into itself and vanishes only at the origin. Below we use only its expansion at infinity.
Since $\varphi_\ell(\zeta)=e^{-\ell}\zeta+O(\zeta^2)$ and $1/G(w)=w^{-1}+O(w^{-3})$, the function $Y_t$ is analytic near
infinity with $Y_t(w)=w+O(1)$. This gives the expansion \eqref{eq:Y}. For $t=1$ we have $\varphi_0(\zeta)=\zeta$ and
$Y_1=G$. For $t=s$ we have $\varphi_{\ell_0}=\psi$ and $g(G(w))=w$, so $\psi(1/G(w))=\rho/(w-w_0)$ and $Y_s(w)=w-w_0$. This proves~(i).

To prove (iii) fix $w$ and write $\varphi=\varphi_\ell(1/G(w))$, so that $Y_t=\sqrt t/\varphi$. By \eqref{eq:loewner} and
\eqref{eq:herglotz}, and because $d\sqrt t/d\ell=-\sqrt t$,
\[
\frac{\partial Y_t}{\partial\ell}=-\frac{\sqrt t}{\varphi}+\frac{\sqrt t}{\varphi}\int_\T\frac{1+\xi\varphi}{1-\xi\varphi}\,d\mu_t(\xi)
=Y_t\int_\T\frac{2\xi\varphi}{1-\xi\varphi}\,d\mu_t(\xi)=2\sqrt t\int_\T\frac{\xi\,Y_t}{Y_t-\sqrt t\,\xi}\,d\mu_t(\xi).
\]
Since $dt/d\ell=-2t$ and $Y/(Y-\sqrt t\,\xi)=1+\sqrt t\,\xi/(Y-\sqrt t\,\xi)$, this gives, for almost every $t$,
\begin{equation}\label{eq:Yt}
\frac{\partial Y_t}{\partial t}=-\int_\T\Bigl(\frac{\xi}{\sqrt t}+\frac{\xi^2}{Y_t-\sqrt t\,\xi}\Bigr)d\mu_t(\xi).
\end{equation}
Inserting $Y_t=w+P-H_t$ and comparing the constant terms and the terms of negative order in $w$, we obtain \eqref{eq:flow}.

It remains to justify the passage to coefficients and to prove (ii). The functions $\varphi_\ell/e^{-\ell}$ are univalent in
$\D$ and normalized at the origin, so the Koebe distortion theorem gives $|\varphi_\ell(\zeta)|\ge\rho|\zeta|/4$ for all
$\ell\in[0,\ell_0]$. Since $g(\ext)$ contains a neighborhood of infinity, we can fix $R_1$ such that the set $\{|w|\ge R_1\}$ lies in
$g(\ext)$, where $G$ is analytic and $1/G(w)\in\D$. Then $Y_t(w)-w$ is analytic in $|w|\ge R_1$,
including the point at infinity, and bounded on the circle $|w|=R_1$ uniformly in $t$. By the maximum principle
there is $M$ with $|Y_t(w)-w|\le M$ for all $|w|\ge R_1$ and all $t\in[s,1]$. We choose $R_0>\max(R_1,2M+2)$. Then $|Y_t(w)-\sqrt t\,\xi|\ge R_0-M-1$
on $|w|=R_0$, so the right-hand side of \eqref{eq:Yt} is bounded on this circle, uniformly in~$t$. For each
fixed $w$ on this circle, $t\mapsto Y_t(w)$ is absolutely continuous, by \eqref{eq:loewner} and because $\varphi_\ell$
does not vanish at $1/G(w)$. Hence $Y_t(w)-Y_s(w)$ is the integral over $[s,t]$ of the right-hand side of \eqref{eq:Yt}.
For almost every $t$ this right-hand side equals $-\frac{Y_t}{2t}\bigl(p(\sqrt t/Y_t,\ell)-1\bigr)$, by \eqref{eq:herglotz}.
It is measurable in $t$ for fixed $w$, because $p(\zeta,\ell)$ is measurable in $\ell$ and analytic in $\zeta$ and
$\ell\mapsto\varphi_\ell(1/G(w))$ is continuous. It is continuous in $w$, hence jointly measurable.
The coefficients $P(t)$ and $h_j(t)$ are Cauchy integrals of $Y_t$ over the circle. Taking Cauchy integrals of this
identity and using Fubini's theorem, we see that each coefficient is Lipschitz in $t$ and that its derivative is, for
almost every $t$, the corresponding Cauchy integral of the right-hand side of \eqref{eq:Yt}. Since there are countably
many coefficients, one null set of values of $t$ serves for all of them. On $|w|=R_0$ the expansion of
$1/(Y_t-\sqrt t\,\xi)$ in powers of $1/w$ converges uniformly in $\xi\in\T$, so these integrals are the coefficients
displayed in \eqref{eq:flow}. The measurability in (ii) was noted after \eqref{eq:herglotz}.
\end{proof}

\begin{remark}\label{rem:slitflow}
The evolution that leads to the slit map is the following. If $\mu_t=\frac12(\delta_1+\delta_{-1})$ for all
$t$, then $P'=0$, and a short computation with \eqref{eq:SFder} shows that $P\equiv0$ and $H_t=S_t$ solve
\eqref{eq:flow}. Here the map $Y_t=w-S_t$ is the inverse of $z+t/z$. It maps the complement of the segment
$[-2\sqrt t,2\sqrt t]$ onto $\{|y|>\sqrt t\}$. This solution does not start from $H_s=0$, since $S_s\ne0$. In
Section~\ref{sec:compare} every evolution \eqref{eq:flow} with $H_s=0$ will be compared with it.
\end{remark}

\section{A family of residues}\label{sec:residue}

The coefficients of $H\in\mm$ are collected in the exponential generating function
$\res\bigl(e^{xw}H\bigr)=\sum_{m\ge0}h_{m+1}x^m/m!$. Along the evolution \eqref{eq:flow} its derivative involves the
residue of $e^{xw}/(w-H-a)$, which depends nonlinearly on the coefficients of $H$. For example, for $a=0$ and $H=h_1/w$ it equals
$\sum_{k\ge0}h_1^kx^{2k}/(2k)!$. To obtain a linear evolution we enlarge the family of functionals. The derivative of
$\res(e^{xw}H)$ in a direction $L$ is $\res(e^{xw}L)$. In this derivative we replace $xw$ by $uxw+(1-u)xH$, with a
parameter $u\in[0,1]$. The functional $K_u$ of Definition~\ref{def:K} below vanishes at $H=0$, and its derivative in a
direction $L$ is $\res(e^{uxw+(1-u)xH}L)$.
The reason for this choice is the identity $uxw+(1-u)xH=uxJ+uax+xH$ with $J=w-H-a$. In the direction $L=1/J$, the
relation $(e^{uxJ}-1)/J=x\int_0^ue^{vxJ}\,dv$ removes the reciprocal, and what remains is an integral of residues of
the same form, with $v$ in place of $u$.
Lemma~\ref{lem:Kder} below expresses the derivative of
each member of the resulting family through members of the same family, so that all of them can be followed
together along the evolution.

\begin{definition}\label{def:K}
For $H\in\mm$ and $0\le u\le1$ let
\begin{equation}\label{eq:K}
K_u(H)=\res\Bigl(e^{uxw}\int_0^{H}e^{(1-u)x\eta}\,d\eta\Bigr)
=\sum_{j,l\ge0}\frac{u^j(1-u)^l}{j!\,(l+1)!}\,\res\bigl(w^jH^{l+1}\bigr)\,x^{j+l},
\end{equation}
a formal power series in $x$. Here the integral stands for the series $\sum_{l\ge0}((1-u)x)^lH^{l+1}/(l+1)!$, and
the residue is taken coefficientwise in $x$: each coefficient of a power of $x$ is a Laurent series in $w$ with only
finitely many positive powers.
\end{definition}

Since $H^{l+1}$ begins with the power $w^{-(l+1)}$, the residue $\res(w^jH^{l+1})$ vanishes for $l>j$, and for $l\le j$
it is a polynomial in $h_1,\ldots,h_{j+1}$ with non-negative integer coefficients. Hence $\cf{m}K_u(H)$ is a polynomial
in $u$ and $h_1,\ldots,h_{m+1}$. For example,
\[
\cf0K_u(H)=h_1,\qquad\cf1K_u(H)=u\,h_2,\qquad\cf2K_u(H)=\tfrac12u^2h_3+\tfrac12u(1-u)h_1^2 .
\]
We record the properties of $K_u$ that will be used.

\begin{lemma}\label{lem:Kbasic}
Let $H\in\mm$ and $0\le u\le1$.
\begin{enumerate}
\item[(i)] $K_0(H)=h_1$ and $K_1(H)=\res(e^{xw}H)=\sum_{m\ge0}h_{m+1}x^m/m!$.
\item[(ii)] $\res\bigl(e^{uxw+(1-u)xH}\bigr)=(1-u)\,x\,K_u(H)$.
\item[(iii)] If $H$ is odd, then $K_u(H)$ contains only even powers of $x$.
\item[(iv)] If $h_j\ge h_j^*\ge0$ for all $j$, where $H^*=\sum h_j^*w^{-j}$, then
$\cf{m}K_u(H)\ge\cf{m}K_u(H^*)\ge0$ for all $m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (iv) are read off from \eqref{eq:K}. For (ii), note that $(1-u)x\int_0^H e^{(1-u)x\eta}d\eta=e^{(1-u)xH}-1$,
and that $\res(e^{uxw})=0$ because $e^{uxw}$ contains no negative power of $w$. For (iii), if $H$ is odd then
$w^jH^{l+1}$ contains only powers of $w$ of the parity of $j+l+1$, so its residue vanishes unless $j+l$ is even.
\end{proof}

For $L\in\mm$ we write
\[
\dd K_u(H)[L]=\frac{d}{d\varepsilon}K_u(H+\varepsilon L)\Big|_{\varepsilon=0}=\res\bigl(e^{uxw+(1-u)xH}\,L\bigr)
\]
for the derivative of $K_u$ at $H$ in the direction $L$. The next lemma shows that, in the direction of
a reciprocal $1/(w-H-a)$, the derivative of $K_u$ is a linear expression in the residues $K_v(H)$ with $v\le u$.

\begin{lemma}\label{lem:Kder}
Let $H\in\mm$, $a\in\C$ and $0\le u\le1$. Then
\begin{equation}\label{eq:Kder}
\dd K_u(H)\Bigl[\frac{1}{w-H-a}\Bigr]=e^{uax}+x^2\int_0^u(1-v)\,e^{(u-v)ax}\,K_v(H)\,dv .
\end{equation}
Moreover
\begin{equation}\label{eq:Kshift}
\dd K_u(H)\Bigl[\frac{\partial H}{\partial w}\Bigr]=-u\,x\,K_u(H).
\end{equation}
\end{lemma}

\begin{proof}
Put $J=w-H-a$. Since $uxw+(1-u)xH=uxJ+uax+xH$, we have
\[
\dd K_u(H)\Bigl[\frac1J\Bigr]=\res\Bigl(e^{uax+xH}\,\frac{e^{uxJ}}{J}\Bigr)
=\res\Bigl(\frac{e^{uax+xH}}{J}\Bigr)+x\int_0^u\res\bigl(e^{uax+xH}e^{vxJ}\bigr)\,dv,
\]
where we used $(e^{uxJ}-1)/J=x\int_0^ue^{vxJ}dv$. In the first term, $e^{xH}=1+O(w^{-1})$ and $1/J=w^{-1}+O(w^{-2})$,
so the residue equals $e^{uax}$. In the second term, $uax+xH+vxJ=(u-v)ax+vxw+(1-v)xH$, and by
Lemma~\ref{lem:Kbasic}(ii) the residue equals $e^{(u-v)ax}(1-v)xK_v(H)$. This proves \eqref{eq:Kder}. For
\eqref{eq:Kshift}, the residue of the derivative with respect to $w$ of
$e^{uxw}\int_0^H e^{(1-u)x\eta}d\eta$ is zero. This derivative equals
$ux\,e^{uxw}\int_0^H e^{(1-u)x\eta}d\eta+e^{uxw+(1-u)xH}\,\partial H/\partial w$, and taking residues gives \eqref{eq:Kshift}.
\end{proof}

All identities in this section are identities between formal power series in $x$ whose coefficients are polynomials in finitely
many of the $h_j$. Consequently, if $H_t$ is the family of Lemma~\ref{lem:flow}, each coefficient of $K_u(H_t)$ is
absolutely continuous in $t$, and \eqref{eq:flow} and \eqref{eq:Kder} give, for almost every $t\in[s,1]$ and all $u\in[0,1]$,
\begin{equation}\label{eq:system}
\frac{\partial}{\partial t}K_u(H_t)=\int_\T\xi^2\Bigl(e^{ua_t(\xi)x}+x^2\int_0^u(1-v)\,e^{(u-v)a_t(\xi)x}\,K_v(H_t)\,dv\Bigr)d\mu_t(\xi).
\end{equation}
This system is linear in the series $K_v(H_t)$. Because of the factor $x^2$, the coefficient of $x^{m}$ on the
right involves, besides the measures $\mu_t$ and the function $P$, only the coefficients of $x^{j}$ with $j\le m-2$ of the
series $K_v(H_t)$, $0\le v\le u$.

\section{Two explicit solutions}\label{sec:model}

For the series $S_\tau$ and $F_\tau$ of Section~\ref{subsec:two} and complex $\tau$, put
\[
U_u(\tau)=K_u(S_\tau),\qquad V_u(\tau)=K_u(F_\tau)\qquad(0\le u\le1).
\]
Their coefficients are polynomials in $u$ and $\tau$. By Lemma~\ref{lem:Kbasic}(i) and the expansions \eqref{eq:S} and \eqref{eq:F},
\begin{equation}\label{eq:UV1}
\cf{0}U_u(\tau)=\cf{0}V_u(\tau)=\tau,\qquad
\cf{2m}U_1(\tau)=\frac{\cat_m\,\tau^{m+1}}{(2m)!},\qquad\cf{2m}V_1(\tau)=\frac{2^{-m}\cat_m\,\tau^{m+1}}{(2m)!}.
\end{equation}

\begin{lemma}\label{lem:model}
Let $0\le u\le1$.
\begin{enumerate}
\item[(i)] The series $U_u(\tau)$ and $V_u(\tau)$ contain only even powers of $x$. For real $\tau\ge0$ the
coefficients of $V_u(\tau)$ and of $U_u(\tau)-V_u(\tau)$ are non-negative.
\item[(ii)] For all complex $\tau$,
\begin{equation}\label{eq:Vder}
\frac{\partial V_u}{\partial\tau}(\tau)=1+x^2\int_0^u(1-v)\,V_v(\tau)\,dv .
\end{equation}
\item[(iii)] Let $t>0$ and let $\chi$ be a random sign with mean $\omega\in[-1,1]$. Then
\begin{equation}\label{eq:Uder}
\E_\chi\Bigl[e^{u\sqrt t\,\chi x}+x^2\int_0^u(1-v)\,e^{(u-v)\sqrt t\,\chi x}\,U_v(t)\,dv\Bigr]
=\frac{\partial U_u}{\partial t}(t)+\frac{\omega\,u\,x}{\sqrt t}\,U_u(t).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since the series $S_\tau$ and $F_\tau$ are odd, the first statement follows from Lemma~\ref{lem:Kbasic}(iii). For
$\tau\ge0$ the coefficients of $S_\tau$ dominate those of $F_\tau$, which are non-negative, by \eqref{eq:S} and
\eqref{eq:F}. The second statement now follows from Lemma~\ref{lem:Kbasic}(iv).

(ii) By the chain rule and \eqref{eq:SFder}, $\partial V_u/\partial\tau=\dd K_u(F_\tau)[1/(w-F_\tau)]$, and
\eqref{eq:Vder} is \eqref{eq:Kder} with $H=F_\tau$ and $a=0$.

(iii) Write $S=S_t$. By \eqref{eq:Kder} with $H=S$ and $a=\sqrt t\,\chi$, the left-hand side of \eqref{eq:Uder} equals
$\dd K_u(S)[L]$ with $L=\E_\chi[1/(w-S-\sqrt t\,\chi)]$. Using $(w-S)^2-t=(w-S)(w-2S)$, which follows from $S(w-S)=t$, we find
\[
L=\frac{w-S+\omega\sqrt t}{(w-S)^2-t}=\frac{1}{w-2S}\Bigl(1+\frac{\omega\sqrt t}{w-S}\Bigr)
=\frac{1}{w-2S}\Bigl(1+\frac{\omega S}{\sqrt t}\Bigr)=\frac{\partial S}{\partial t}-\frac{\omega}{\sqrt t}\,\frac{\partial S}{\partial w},
\]
by \eqref{eq:SFder}. Now $\dd K_u(S)[\partial S/\partial t]=\partial U_u/\partial t$ by the chain rule, and
$\dd K_u(S)[\partial S/\partial w]=-uxU_u(t)$ by \eqref{eq:Kshift}.
\end{proof}

By \eqref{eq:Vder}, the chain rule and
\eqref{eq:q},
\[
\frac{\partial}{\partial t}V_u\bigl(h_1(t)\bigr)=\int_{\T}\xi^2\Bigl(1+x^2\int_0^u(1-v)\,V_v\bigl(h_1(t)\bigr)\,dv\Bigr)d\mu_t(\xi)
\]
for almost every $t$. That is, the series $V_u(h_1(t))$ satisfy \eqref{eq:system} with every $a_t(\xi)$ replaced by $0$. Thus $F_\tau$ with
$\tau=h_1(t)$ is the evolution in which the measures $\mu_t$ enter only through $h_1'(t)=\int\xi^2\,d\mu_t$.
This is why $V_u(h_1(t))$ is subtracted from $K_u(H_t)$ in Proposition~\ref{prop:compare} below, and it is what
produces the center in \eqref{eq:disk}. Equation \eqref{eq:Uder} says that the series $U_u(t)$ satisfy \eqref{eq:system} with $P\equiv0$ and
with the measure on the circle replaced by a random sign, up to the last term, which will account for the change of
the constant term $P(t)$.

\section{The comparison}\label{sec:compare}

We return to the setting of Lemma~\ref{lem:flow}: $g\in\Sig$ omits the closed disk with center $w_0$ and radius
$\rho=\sqrt s$, and $Y_t=w+P(t)-H_t$, $h_1(t)$ and $\mu_t$ are as in that lemma.

\begin{proposition}\label{prop:compare}
For all $n\ge0$, $t\in[s,1]$, $u\in[0,1]$ and $c\in\C$,
\begin{equation}\label{eq:compare}
\Bigl|\cf{2n}\Bigl(e^{cx}K_u(H_t)-V_u\bigl(h_1(t)\bigr)\Bigr)\Bigr|
\le\cf{2n}\Bigl(e^{|c-uP(t)|\,x}\,U_u(t)-V_u(t)\Bigr).
\end{equation}
\end{proposition}

The exponentials $e^{cx}$ and $e^{|c-uP(t)|x}$ multiply only $K_u(H_t)$ and $U_u(t)$, not the series
$V_u$. On the left, $V_u$ is evaluated at the complex number $h_1(t)$, and on the right at the real number $t$. For $c=0$,
$u=1$ and $t=1$, inequality \eqref{eq:compare} is equivalent to inequality \eqref{eq:disk} with $m=n$ for functions
that omit a disk. Section~\ref{sec:proofs} gives the details and removes this restriction by a dilation. The exponent $|c-uP(t)|$ on the right is chosen so that its derivative with respect to $t$ produces the
last term of \eqref{eq:Uder}. The proof is by induction on $n$, and the additional parameters $u$ and $c$ are needed for it. Indeed, by
\eqref{eq:lambdader} below, the coefficient of $x^{2n}$ of the derivative with respect to $t$ of
$e^{cx}K_u(H_t)-V_u(h_1(t))$ involves, besides an explicit term, only coefficients of $x^{2n-2}$ of series of the same form, with other
values $v\le u$ and $c+(u-v)a_t(\xi)$ of the two parameters. In the induction
step, the modulus of each term will be bounded by a convex function of $|Z+\beta\xi|^2$, where $Z=c-uP(t)$ and
$\beta\ge0$, and the following elementary inequality will replace the integral over $\xi\in\T$ by an average over
two points.

\begin{lemma}\label{lem:chord}
Let $\Phi$ be a convex function on $[0,\infty)$, let $\mu$ be a probability measure on $\T$, let $Z\in\C$ and $r=|Z|$,
and put $\omega=\re\bigl(\overline Z\int\xi\,d\mu(\xi)\bigr)/r$ if $r>0$ and $\omega=0$ if $r=0$. Then, for every $\beta\ge0$,
\[
\int_\T\Phi\bigl(|Z+\beta\xi|^2\bigr)\,d\mu(\xi)\le\E_\chi\,\Phi\bigl((r+\beta\chi)^2\bigr),
\]
where $\chi$ is a random sign with mean $\omega$.
\end{lemma}

\begin{proof}
Let $\xi\in\T$ and put $\omega_\xi=\re(\overline Z\xi)/r$ if $r>0$ and $\omega_\xi=0$ if $r=0$. Then $|\omega_\xi|\le1$ and
\[
|Z+\beta\xi|^2=r^2+\beta^2+2\beta r\omega_\xi=\frac{1+\omega_\xi}{2}(r+\beta)^2+\frac{1-\omega_\xi}{2}(r-\beta)^2,
\]
so convexity gives
$\Phi(|Z+\beta\xi|^2)\le\frac{1+\omega_\xi}{2}\Phi((r+\beta)^2)+\frac{1-\omega_\xi}{2}\Phi((r-\beta)^2)$.
Integrating with respect to $\mu$ and using $\int \omega_\xi\,d\mu(\xi)=\omega$ proves the lemma.
\end{proof}

Note that the mean $\omega$ in Lemma~\ref{lem:chord} does not depend on $\beta$ or on $\Phi$. Hence one random sign
serves for every scale $\beta$ and every convex function at once. This is what will allow us to treat all terms of
the derivative together.

\begin{proof}[Proof of Proposition~\ref{prop:compare}]
We use induction on $n$. For $n=0$ both sides of \eqref{eq:compare} vanish, since
$\cf0K_u(H_t)=h_1(t)=\cf0V_u(h_1(t))$ and $\cf0U_u(t)=t=\cf0V_u(t)$ by \eqref{eq:UV1}. Let $n\ge1$ and suppose that
\eqref{eq:compare} holds with $n-1$ in place of $n$, for all $t$, $u$ and $c$. Fix $u\in[0,1]$ and $c\in\C$, write
$Z(t)=c-uP(t)$ and $r(t)=|Z(t)|$, and put
\[
\lambda(t)=\cf{2n}\Bigl(e^{cx}K_u(H_t)-V_u\bigl(h_1(t)\bigr)\Bigr),\qquad
\Lambda(t)=\cf{2n}\Bigl(e^{r(t)x}\,U_u(t)-V_u(t)\Bigr).
\]
Both functions are absolutely continuous on $[s,1]$. At $t=s$ we have $H_s=0$ and $h_1(s)=0$, so $\lambda(s)=0$,
while $\Lambda(s)\ge\cf{2n}(U_u(s)-V_u(s))\ge0$ by Lemma~\ref{lem:model}(i). It therefore suffices to prove that
\begin{equation}\label{eq:goal}
|\lambda'(t)|\le\Lambda'(t)\qquad\text{for almost every }t\in[s,1],
\end{equation}
for then $|\lambda(t)|\le\int_s^t|\lambda'|\le\Lambda(t)-\Lambda(s)\le\Lambda(t)$.

\emph{The derivative of $\lambda$.} By \eqref{eq:system}, and by \eqref{eq:Vder} and \eqref{eq:q}, for almost every $t$,
\begin{equation}\label{eq:lambdader}
\lambda'(t)=\int_\T\xi^2\,\cf{2n}\Bigl(e^{(c+ua)x}-1+x^2\int_0^u(1-v)\Bigl(e^{(c+(u-v)a)x}K_v(H_t)-V_v\bigl(h_1(t)\bigr)\Bigr)dv\Bigr)d\mu_t(\xi),
\end{equation}
where $a=a_t(\xi)=\sqrt t\,\xi-P(t)$. After multiplication by $x^2$, the coefficient of $x^{2n}$ of the inner integral
is the integral of the coefficient of $x^{2n-2}$ of the expression $e^{c'x}K_v(H_t)-V_v(h_1(t))$ with $c'=c+(u-v)a$,
and the induction hypothesis applies to this coefficient. Since $c'-vP(t)=Z(t)+(u-v)\sqrt t\,\xi$ and
$c+ua=Z(t)+u\sqrt t\,\xi$, we obtain, using $|\xi|=1$,
\begin{equation}\label{eq:lambdabound}
|\lambda'(t)|\le\int_\T\Bigl(\Psi\bigl(|Z+u\sqrt t\,\xi|^2\bigr)+\int_0^u(1-v)\,\Phi_v\bigl(|Z+(u-v)\sqrt t\,\xi|^2\bigr)\,dv\Bigr)d\mu_t(\xi),
\end{equation}
where $Z=Z(t)$ and, for $y\ge0$,
\[
\Psi(y^2)=\cf{2n}\bigl(e^{yx}-1\bigr)=\frac{y^{2n}}{(2n)!},\qquad
\Phi_v(y^2)=\cf{2n-2}\bigl(e^{yx}U_v(t)-V_v(t)\bigr)\quad(0\le v\le u).
\]
Because $U_v(t)$ contains only even powers of $x$ and has non-negative coefficients (Lemma~\ref{lem:model}(i)),
$\cf{2n-2}(e^{yx}U_v(t))=\sum_{k=0}^{n-1}\frac{y^{2k}}{(2k)!}\cf{2n-2-2k}U_v(t)$ is a polynomial in $y^2$ with
non-negative coefficients. Thus $\Psi$ and all the $\Phi_v$ are convex functions of $y^2\in[0,\infty)$.

\emph{Reduction to a random sign.} Let $\omega=\omega(t)$ be the number associated with $\mu=\mu_t$ and $Z=Z(t)$ in
Lemma~\ref{lem:chord}, and let $\chi$ be a random sign with mean $\omega$. Exchanging the integrals over $v$ and
$\xi$ in \eqref{eq:lambdabound} and applying that lemma for each fixed $v$, with $\beta=u\sqrt t$ and $\beta=(u-v)\sqrt t$, we obtain averages of $\Psi(y^2)$ and
$\Phi_v(y^2)$ with $y=r+\beta\chi$. This number may be negative. However, the coefficient of an even power of $x$ in
$e^{yx}$ or in $e^{yx}U_v(t)$ is unchanged when $y$ is replaced by $-y$, so the formulas that define $\Psi$ and
$\Phi_v$ remain valid for it. We get
\begin{align}
|\lambda'(t)|&\le\E_\chi\,\cf{2n}\Bigl(e^{(r+u\sqrt t\,\chi)x}-1+x^2\!\int_0^u\!(1-v)\bigl(e^{(r+(u-v)\sqrt t\,\chi)x}U_v-V_v\bigr)dv\Bigr)\notag\\
&=\cf{2n}\Bigl(e^{rx}\,\E_\chi\Bigl[e^{u\sqrt t\,\chi x}+x^2\!\int_0^u\!(1-v)e^{(u-v)\sqrt t\,\chi x}U_v\,dv\Bigr]-1-x^2\!\int_0^u\!(1-v)V_v\,dv\Bigr)\notag\\
&=\cf{2n}\Bigl(e^{rx}\Bigl(\frac{\partial U_u}{\partial t}+\frac{\omega\,u\,x}{\sqrt t}U_u\Bigr)-\frac{\partial V_u}{\partial t}\Bigr),\label{eq:rhs}
\end{align}
where $r=r(t)$, the series $U_v$, $V_v$ and their derivatives are evaluated at $t$, and the last step uses
\eqref{eq:Uder} and \eqref{eq:Vder}.

\emph{The derivative of $\Lambda$.} The coefficient $\cf{2n}(e^{rx}U_u(t))$ is a polynomial in $r^2$ and $t$, and
$r(t)^2=|c-uP(t)|^2$ is absolutely continuous. By \eqref{eq:flow},
\[
\frac{d}{dt}\,r(t)^2=-2u\,\re\bigl(\overline{Z(t)}\,P'(t)\bigr)=\frac{2u}{\sqrt t}\,\re\Bigl(\overline{Z(t)}\int_\T\xi\,d\mu_t(\xi)\Bigr)=\frac{2u\,\omega(t)\,r(t)}{\sqrt t}
\]
for almost every $t$. When $r(t)=0$ both sides vanish. For $r>0$ the derivative of $\cf{2n}(e^{rx}U_u)$ with respect to
$r^2$ is $\frac{1}{2r}\cf{2n}(xe^{rx}U_u)$, and for $r=0$ we have $\cf{2n}(xU_u)=0$, because $U_u$ contains only even
powers of $x$. It follows that
\[
\Lambda'(t)=\cf{2n}\Bigl(e^{rx}\Bigl(\frac{\omega\,u\,x}{\sqrt t}U_u+\frac{\partial U_u}{\partial t}\Bigr)-\frac{\partial V_u}{\partial t}\Bigr)
\]
for almost every $t$, which is the right-hand side of \eqref{eq:rhs}. This proves \eqref{eq:goal} and the proposition.
\end{proof}

\section{Proofs of Theorems \ref{thm:odd} and \ref{thm:disk}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:disk}]
Suppose first that $g$ omits a closed disk, and apply Proposition~\ref{prop:compare} with $t=1$, $u=1$, $c=0$ and
$n=m$. Below, $H_1$ is the series $H_t$ at $t=1$, while the subscript of $K_1$, $U_1$ and $V_1$ is the
parameter $u=1$. By Lemma~\ref{lem:flow}(i) we have $P(1)=0$, $h_j(1)=-B_j$ and $h_1(1)=b_1$, so Lemma~\ref{lem:Kbasic}(i) and
\eqref{eq:UV1} give
\begin{gather*}
\cf{2m}K_1(H_1)=-\frac{B_{2m+1}}{(2m)!},\qquad\cf{2m}V_1(b_1)=\frac{2^{-m}\cat_m\,b_1^{m+1}}{(2m)!},\\
\cf{2m}\bigl(U_1(1)-V_1(1)\bigr)=\frac{(1-2^{-m})\cat_m}{(2m)!}.
\end{gather*}
Thus \eqref{eq:compare} is \eqref{eq:disk}, divided by $(2m)!$.

Now let $g\in\Sig$ be arbitrary. For $R>1$ the function $g_R(z)=g(Rz)/R$ belongs to $\Sig$, and it omits the set
$\{g(z)/R:1<|z|\le R\}$, which has interior points. Hence it omits a closed disk of radius less than one. Its
coefficients are $b_kR^{-k-1}$, and its inverse is $G(Rw)/R$, with coefficients $B_nR^{-n-1}$. Applying
\eqref{eq:disk} to $g_R$ and multiplying by $R^{2m+2}$, we obtain
\[
\bigl|B_{2m+1}+2^{-m}\cat_m\,b_1^{m+1}\bigr|\le\bigl(1-2^{-m}\bigr)\cat_m\,R^{2m+2},
\]
and \eqref{eq:disk} follows as $R\to1$. The last statement of the theorem follows from the triangle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
By Theorem~\ref{thm:disk} and the inequality $|b_1|\le1$ of \eqref{eq:area},
\[
|B_{2m+1}|\le\cat_m-2^{-m}\cat_m\bigl(1-|b_1|^{m+1}\bigr)\le\cat_m .
\]
The inequality $|b_1|\le1$ also follows without the area theorem. If $g$ omits a closed disk, then integrating
\eqref{eq:q} over $[s,1]$ gives $|b_1|=|h_1(1)|\le1-s$, because the $\mu_t$ are probability measures. Applied to the
functions $g_R$ of the preceding proof, this gives $|b_1|\le R^2$ for every $R>1$.
If $|B_{2m+1}|=\cat_m$ for some $m$, then $|b_1|=1$, and \eqref{eq:area} gives $g(z)=z+b_1/z$. Conversely, these
functions satisfy $|B_{2m+1}|=\cat_m$ for every $m$ by \eqref{eq:slitcoef}.
\end{proof}

\begin{remark}\label{rem:disk}
The proof gives more for functions that omit a disk. In the proof of Proposition~\ref{prop:compare} we discarded the
initial value $\Lambda(s)\ge0$. Keeping it, with $u=1$, $c=0$ and $r(s)=|P(s)|=|w_0|$, we find that every $g\in\Sig$
that omits the closed disk with center $w_0$ and radius $\rho<1$ satisfies
\[
\bigl|B_{2m+1}+2^{-m}\cat_m\,b_1^{m+1}\bigr|\le\bigl(1-2^{-m}\bigr)\cat_m
-\Bigl(\,\sum_{k=0}^{m}\binom{2m}{2k}\cat_{m-k}\,|w_0|^{2k}\rho^{2(m-k+1)}-2^{-m}\cat_m\,\rho^{2m+2}\Bigr).
\]
\end{remark}

For $w_0=0$, sharp bounds of $|B_{2m+1}|$ in terms of $\rho$ are due to Tammi~\cite{Tammi88} for $m\le2$ and, on
a range of $\rho$, for $m=3$ and $m=4$ (see question~(3) in Section~\ref{sec:discussion}).

\section{Even orders}\label{sec:even}

In this section we prove Theorem~\ref{thm:even}. The proof is elementary and does not use the earlier results
for the even orders with $q\ge5$ \cite{CSS,Kuznetsov} that are described in Section~\ref{subsec:even}. Recall that
$nB_n$ is the coefficient of $z^{-1}$ in $-g(z)^n$.

\begin{proof}[Proof of Theorem~\ref{thm:even}(a)]
Let $0<\kappa<1$ and $g(z)=z-(1-\kappa^2)/(z-\kappa)$. For $\kappa=\frac12$ this is the function in the statement.
If $g(z)=g(z')$ with $z\ne z'$, then $(z-\kappa)(z'-\kappa)=-(1-\kappa^2)$, that is, $z'=(\kappa z-1)/(z-\kappa)$. Since
$|z-\kappa|^2-|\kappa z-1|^2=(1-\kappa^2)(|z|^2-1)$, the point $z'$ lies in $\D$ whenever $z\in\ext$, and in $\T$ whenever
$z\in\T$. Hence $g$ is univalent in $\ext$, and $g(\ext)$ does not meet $g(\T)$. Conversely, let $w\in\C\setminus g(\T)$.
The equation $g(z)=w$ reads $(z-\kappa)^2+(\kappa-w)(z-\kappa)=1-\kappa^2$. The product of the values of $z-\kappa$ at its two
roots is $-(1-\kappa^2)\ne0$, so neither root is the pole $\kappa$, and the roots are a point $z$ and the point
$z'=(\kappa z-1)/(z-\kappa)$. Neither root lies on $\T$, so by the identity above exactly one of them lies in $\ext$. Thus
$g(\ext)=\C\setminus g(\T)$. The expansion of $g$ is $g(z)=z-(1-\kappa^2)\sum_{k\ge1}\kappa^{k-1}z^{-k}$, so $g\in\Sig$ with
$b_k=-(1-\kappa^2)\kappa^{k-1}$. The two critical points $z=\kappa\pm i\sqrt{1-\kappa^2}$ of $g$ lie on $\T$. Since
$g(z)-(1-\kappa^2)/\kappa=z(\kappa z-1)/(\kappa(z-\kappa))$ has modulus $1/\kappa$ on $\T$, the function $g$
maps $\T$ onto an arc of the circle with center $(1-\kappa^2)/\kappa$ and radius $1/\kappa$, covering each endpoint
once and every other point of the arc twice (Figure~\ref{fig:domains}(d)). From $B_4=-(b_4+3b_1b_2)$ we obtain
\begin{equation}\label{eq:arcB4}
-B_4=-(1-\kappa^2)\kappa^3+3(1-\kappa^2)^2\kappa=\kappa(1-\kappa^2)(3-4\kappa^2),
\end{equation}
which equals $\frac34$ for $\kappa=\frac12$. On the other hand, for $n=4$ we have $q=5$ and $k=1$, so
$\sigma_4={\frac14\binom{8/5}{1}=\frac25}$.
\end{proof}

\begin{remark}\label{rem:arcmax}
The value $\frac34$ is not the largest in this family. The right-hand side of \eqref{eq:arcB4} is largest for
$\kappa^2=(21-\sqrt{201})/40$, that is, $\kappa=0.4129\ldots$, where it equals $0.7939\ldots$. We do not know whether
this is the maximum of $|B_4|$ over $\Sig$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:even}(b)]
Let $m\ge3$ and $g(z)=z+\beta z^{-1}+\gamma z^{-2}$ with $\beta=1-\frac1m$ and $\gamma=\frac1{2m}$. For distinct
$z,z'\in\ext$,
\[
\frac{g(z)-g(z')}{z-z'}=1-\frac{\beta}{zz'}-\frac{\gamma(z+z')}{z^2z'^2},
\]
and the two subtracted terms have moduli less than $\beta$ and $2\gamma$. Since $\beta+2\gamma=1$, the quotient does not
vanish, and $g\in\Sig$. Since all coefficients of $g$ are non-negative, every term in the expansion of $g(z)^{2m}$ has a
non-negative coefficient. The terms that consist of $m$ factors $z$, $m-1$ factors $\beta z^{-1}$ and one factor $\gamma z^{-2}$
contribute $\frac{(2m)!}{m!\,(m-1)!}\beta^{m-1}\gamma\,z^{-1}=\binom{2m-1}{m}\beta^{m-1}z^{-1}$. Hence
\begin{equation}\label{eq:evenlower}
2m\,|B_{2m}|\ \ge\ \binom{2m-1}{m}\Bigl(1-\frac1m\Bigr)^{m-1}=\frac12\binom{2m}{m}\Bigl(1-\frac1m\Bigr)^{m-1}
>\frac16\binom{2m}{m},
\end{equation}
because $(1-\frac1m)^{-(m-1)}=(1+\frac1{m-1})^{m-1}<e<3$. This is the first inequality in (b).

To compare with $\sigma_{2m}$, let $q\ge3$ be the least prime divisor of $2m+1$ and $k=(2m+1)/q$. Then
$4m/q=2k-2/q$ lies between $k-1$ and $2k$, and $\binom{x}{k}$ increases with $x$ for $x\ge k-1$, so
\[
2m\,\sigma_{2m}=\binom{2k-2/q}{k}<\binom{2k}{k}.
\]
Suppose first that $m\ne4$. Then $m-k\ge2$. Indeed, for $m=3$ we have $q=7$ and $k=1$, and for $m\ge5$ we have
$m-k\ge m-\frac{2m+1}{3}=\frac{m-1}{3}>1$, and $m-k$ is an integer. Since $\binom{2l}{l}/\binom{2l-2}{l-1}=4-\frac2l\ge3$ for $l\ge2$, applying this for $l=k+1,\ldots,m$ we get
$\binom{2m}{m}\ge9\binom{2k}{k}$, and \eqref{eq:evenlower} gives $2m|B_{2m}|>\frac32\binom{2k}{k}>2m\,\sigma_{2m}$.
For $m=4$ we have $q=3$ and $k=3$, so $\sigma_8=\frac18\binom{16/3}{3}=\frac{130}{81}$, while \eqref{eq:evenlower} gives
$|B_8|\ge\frac{35}{8}\bigl(\frac34\bigr)^3=\frac{945}{512}>\frac{130}{81}$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Springer's conjecture thus holds at every odd order and, by the classical theorem of Schiffer and Golusin, at
order two. It fails at every even order $n\ge4$: by~\cite{CSS,Kuznetsov} when $n+1$ is not divisible by~$3$, and by
the explicit functions of Theorem~\ref{thm:even} in every case. At odd orders the inverse coefficient $B_{2m+1}$ lies in the disk
\eqref{eq:disk}, which touches the circle $|B_{2m+1}|=\cat_m$ only when $|b_1|=1$.

The bound $|B_{2m+1}|\le\cat_m-2^{-m}\cat_m(1-|b_1|^{m+1})$ that follows from Theorem~\ref{thm:disk} is weaker than
bounds in terms of $|b_1|$ that are contained in earlier proofs. Schober's first paper \cite[pp.~114--115]{Schober77} has $|B_5|\le1+|b_1|^2$,
$|B_7|\le\frac32+\frac72|b_1|^2$, $|B_9|\le7+7|b_1|^2$ and similar bounds for $B_{11}$ and $B_{13}$. Schober's second
paper \cite[pp.~414--418]{Schober79} has, in the full class, $|B_9|\le4+9|b_1|^2+|b_1|^4$ and, from its
inequality~(9) with $k=1$, $|B_{15}|\le\frac{2467}{6}+\frac{107}{6}|b_1|^2$, which for $|b_1|<1$ is smaller than the
bound $|B_{15}|\le415+14|b_1|^2$ of Ren \cite[Chinese original, p.~195]{Ren80}. Each of these bounds is smaller than the bound for
$|B_{2m+1}|$ obtained from \eqref{eq:disk}, for every $|b_1|<1$, and by the triangle inequality they
imply \eqref{eq:disk} for these $m$ when $|b_1|$ is below a threshold depending on $m$ (for $m=2$, when
$|b_1|\le(\sqrt5-1)/2$). Bounds of this kind also appear in, or follow from, the four notes
\cite{Xiao,Wang83,WangYang,YangN16} on the orders $23$, $25$, $29$ and $31$. At the orders $23$ and $31$ the bound
obtained from \eqref{eq:disk} is the smaller one for every $|b_1|<1$. At the order $29$ the earlier bound is the
smaller one for every $|b_1|<1$, and at the order $25$ it is the smaller one when $|b_1|\le0.72$ and the larger
one when $0.73\le|b_1|<1$. For $m\ge17$ we know of no earlier bound in
terms of $b_1$ in the full class. The paper~\cite{Gao} treats $m=17$ when $b_2=0$.

Theorem~\ref{thm:odd} answers the part of Problem~6.4 of \cite{HL} that concerns the inverse coefficients of odd
order. Problem~6.6 of \cite{HL} asks for the orders of magnitude of the inverse coefficients. At the odd orders the
maxima are the numbers in Springer's formula \cite[(95)]{Springer}, and with $N=m+1$ we have
\begin{equation}\label{eq:asymp}
\max_{g\in\Sig}|B_{2N-1}|=\frac{(2N-2)!}{N!\,(N-1)!}\sim\frac{2^{2N-2}}{\sqrt{\pi N^{3}}}\qquad(N\to\infty),
\end{equation}
because $(2N-2)!/(N!\,(N-1)!)=\frac1N\binom{2N-2}{N-1}$ and $\binom{2k}{k}\sim4^k/\sqrt{\pi k}$.
Springer's formula~(96), obtained by applying Stirling's formula to the factorials in~(95), contains an
extraneous factor $e$ on the right-hand side. For $N=10$, for example, the number in~(95) is $4862$, the asymptotic
expression in \eqref{eq:asymp} is about $4677$, whereas Springer's formula~(96) gives about $12713$. Problem~6.6 of
\cite{HL} states a lower bound with the right-hand side of~(96): it says that
$|B_{2N-1}|>(1-\varepsilon)\,2^{2N-2}e/\sqrt{\pi N^3}$ is possible for all sufficiently large $N$. With the
factor $e$ removed, the statement follows from $g(z)=z+1/z$ and \eqref{eq:asymp}, and Theorem~\ref{thm:odd} shows
that the constant cannot be improved.

For even $n$, Theorem~\ref{thm:even}(b) gives a lower bound of the order $2^nn^{-3/2}$ for $\sup_{g\in\Sig}|B_n|$,
whereas Springer's estimate $|B_n|\le2^n/n$ \cite[(94)]{Springer} holds for every $n$ and is larger by a factor of
the order $\sqrt n$. Subsequent work by Li~\cite[Theorem~8 and Section~2]{Li26} used the circular-arc construction of
Section~\ref{sec:even} to establish the sharp asymptotic
$\sup_{g\in\Sig}|B_{2m}|\sim\frac{1}{2m}\binom{2m}{m}\sim\frac{4^m}{2\sqrt{\pi}\,m^{3/2}}$ as $m\to\infty$, and to
construct an explicit counterexample to Pommerenke's mean-modulus inequality for functions in $\Sig$ omitting the
origin. Earlier, Baernstein and Schober~\cite{BaernsteinSchober} deduced
Loewner's bounds from estimates of integral means and obtained, by the same method, sharp bounds for the inverse
coefficients of meromorphic univalent functions in the unit disk with a pole at a prescribed point. For the class
$\Sig$ they give no bound and describe Springer's problem as one that ``remains open''
\cite[p.~78]{BaernsteinSchober}.

Several natural questions remain.
\begin{enumerate}
\item[(1)] \emph{Even orders.} What is the exact maximum of $|B_n|$ over $\Sig$ for fixed even $n\ge4$, and which
functions attain it? While~\cite{Li26} settles the leading asymptotic as $n\to\infty$, the exact value and extremal
maps remain open at every fixed even order.
Already for $n=4$ we do not know the maximum;
the circular arc maps give $|B_4|=\kappa(1-\kappa^2)\,|3-4\kappa^2|$, which is about $0.794$ for $\kappa\approx0.413$
(Remark~\ref{rem:arcmax}).
\item[(2)] \emph{The exact region at odd orders.} What is the exact range of $B_{2m+1}$ over the functions $g\in\Sig$ with
a prescribed first coefficient $b_1$? Theorem~\ref{thm:disk} places this range in a disk with center
$-2^{-m}\cat_m b_1^{m+1}$ and radius $(1-2^{-m})\cat_m$, which is not the exact range in general. For example, for $m=2$
and $b_1=0$ we have $B_5=-(b_5+2b_2^2)$, and the Grunsky inequality $|b_5+b_2^2|\le\frac13$ together with
$|b_2|\le\frac23$ gives $|B_5|\le\frac79$, whereas \eqref{eq:disk} gives $\frac32$ and Schober's bound
$1+|b_1|^2$ \cite[p.~114]{Schober77} gives $1$. The bound $\frac79$ is attained by the
three-slit map $g_3$, and the functions $e^{i\alpha}g_3(Re^{-i\alpha}z)/R$ with $R\ge1$ and $\alpha$ real, together
with the identity map, show that the exact range is the closed disk of radius $\frac79$.
\item[(3)] \emph{Omitted disks and quasiconformal extensions.} For functions $g\in\Sig$ that omit the closed disk with
center $w_0$ and radius $\rho$, Remark~\ref{rem:disk} improves \eqref{eq:disk}. For $w_0=0$ the sharp
bounds of the first odd inverse coefficients are known. Let $g_\rho$ be the map defined by
$g_\rho+\rho^2/g_\rho=z+1/z$, which maps $\ext$ onto the exterior of the disk $|w|\le\rho$ minus two radial slits.
Tammi~\cite{Tammi88} proved that, among the functions in $\Sig$ that omit this disk, $g_\rho$ maximizes $|B_1|$,
$|B_3|$ and $|B_5|$ for every $\rho$, $|B_7|$ at least for $\rho\le0.8569$, and $|B_9|$ at least for
$\rho\le0.7689$. For $g_\rho$ one finds $|B_3|=1-\rho^2$ and $|B_5|=(1-\rho^2)(2-\rho^2)$. For $g_\rho$, equality holds in Remark~\ref{rem:disk} when $m=1$ but not when $m=2$; at $m=2$ the sharp bound
of $|B_5|$ is Tammi's. Tammi also showed that $|B_2|$ is maximized by the corresponding map with three slits. What are
the sharp bounds for the remaining orders and radii, for $w_0\ne0$, and in terms of $b_1$? In a different normalization, where the omitted disk is centered at the origin and the constant
term of the function is left free, Siejka and Tammi~\cite{SiejkaTammi} determined the sharp bounds for all inverse
coefficients, extending the theorem of Bazilevich~\cite[p.~692]{Bazilevich} and Netanyahu~\cite{Netanyahu} on
non-vanishing functions (see also
Siejka~\cite{Siejka86,Siejka87}). Since a translation
changes the inverse coefficients, their bounds do not apply directly to the class $\Sig$. Schober~\cite{Schober79}
obtained bounds for $B_3,\ldots,B_{15}$ in the subclasses of functions with a $k$-quasiconformal extension, where
$0<k<1$ (the case $k=1$ is the full class). Does the
method of this paper yield sharp bounds in these subclasses for every odd order?
\end{enumerate}

\section*{Acknowledgments}
{\interlinepenalty=10000
We thank Cheng Li for correspondence following the first version of this paper and for sharing~\cite{Li26}.

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.\par}


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}

\bibitem{BaernsteinSchober} A. Baernstein II and G. Schober, Estimates for inverse coefficients of univalent
functions from integral means, \emph{Israel J. Math.} \textbf{36} (1980), 75--82.

\bibitem{Bazilevich} I. E. Bazilevich, Compl\'ement \`a mes notes ``Zum Koeffizientenproblem der schlichten
Funktionen'' et ``Sur les th\'eor\`emes de Koebe-Bieberbach'' (in Russian, with a summary in French),
\emph{Mat. Sb.} \textbf{2(44)} (1937), 689--698.

\bibitem{CSS} A. Chang, M. M. Schiffer and G. Schober, On the second variation for univalent functions,
\emph{J. Analyse Math.} \textbf{40} (1981), 203--238.

\bibitem{Chen} J. Chen, On the Springer conjecture for the coefficients of inverses of meromorphic univalent
functions (in Chinese), \emph{J. Fudan Univ. Nat. Sci.} (1982), no.~2, 211--219. Cited from its abstract in CNKI.

\bibitem{Ding} Z. Ding, On the Springer conjecture for the coefficients of the inverses of univalent meromorphic
functions (in Chinese), \emph{Ziran Zazhi (Nature Magazine)} (1982), no.~7, 553. Cited from its record in CNKI.

\bibitem{Duren} P. L. Duren, \emph{Univalent Functions}, Grundlehren der mathematischen Wissenschaften 259,
Springer-Verlag, New York, 1983.

\bibitem{Gao} C. Gao, On the Springer's conjecture, \emph{J. Hunan Univ.} \textbf{11} (1984), no.~1, 119--121. Cited from Zbl~0593.30021.

\bibitem{Golusin} G. M. Golusin, Einige Koeffizientenabsch\"atzungen f\"ur schlichte Funktionen,
\emph{Mat. Sb.} \textbf{3(45)} (1938), 321--330.

\bibitem{Gumenyuk} P. Gumenyuk, Parametric representation of univalent functions with boundary regular fixed points,
\emph{Constr. Approx.} \textbf{46} (2017), 435--458. Preprint: \url{https://arxiv.org/abs/1603.04043}

\bibitem{HL} W. K. Hayman and E. F. Lingham, \emph{Research Problems in Function Theory: Fiftieth Anniversary Edition},
Problem Books in Mathematics, Springer, Cham, 2019.

\bibitem{Huang} X. Huang, On the Springer's conjecture of the coefficients of univalent meromorphic functions,
\emph{Chinese Ann. Math. Ser. A} \textbf{4} (1983), 713--716. Cited from Zbl~0557.30016 and its abstract in CNKI.

\bibitem{Kubota74} Y. Kubota, A coefficient inequality for certain meromorphic univalent functions,
\emph{K\=odai Math. Sem. Rep.} \textbf{26} (1974), 85--94.

\bibitem{Kubota75} Y. Kubota, On the fourth coefficient of meromorphic univalent functions,
\emph{K\=odai Math. Sem. Rep.} \textbf{26} (1975), 267--288.

\bibitem{Kubota} Y. Kubota, Coefficients of meromorphic univalent functions, \emph{K\=odai Math. Sem. Rep.}
\textbf{28} (1977), 253--261.

\bibitem{Kubota89} Y. Kubota, A coefficient inequality for meromorphic univalent functions, in: \emph{Analytic
Function Theory of One Complex Variable}, Pitman Res. Notes Math. Ser. 212, 1989, pp.~77--85. Cited from Zbl~0681.30010.

\bibitem{Kuznetsov} V. O. Kuznetsov, On properties of associated quadratic differentials in some extremal
problems (in Russian), \emph{Zap. Nauchn. Sem. Leningrad. Otdel. Mat. Inst. Steklov. (LOMI)} \textbf{168} (1988),
85--97. English translation: \emph{J. Soviet Math.} \textbf{53} (1991), no.~3, 277--284.

\bibitem{LeungSchober} Y. J. Leung and G. Schober, Some coefficient problems and applications,
\emph{Pacific J. Math.} \textbf{145} (1990), 71--95.

\bibitem{Li26} C. Li, Sharp radial moments and even inverse coefficients of exterior univalent maps,
November 2026. Preprint: \url{https://hexagonmath.org/2611.01323v1}

\bibitem{Loewner} K. L\"owner, Untersuchungen \"uber schlichte konforme Abbildungen des Einheitskreises. I,
\emph{Math. Ann.} \textbf{89} (1923), 103--121.

\bibitem{MRJ} M. L. Mogra, T. R. Reddy and O. P. Juneja, Meromorphic univalent functions with positive coefficients,
\emph{Bull. Austral. Math. Soc.} \textbf{32} (1985), 161--176.

\bibitem{Netanyahu} E. Netanyahu, Extremal problems for schlicht functions in the exterior of the unit circle,
\emph{Canad. J. Math.} \textbf{17} (1965), 335--341.

\bibitem{Pommerenke} Ch. Pommerenke, \emph{Univalent Functions}, Vandenhoeck \& Ruprecht, G\"ottingen, 1975.

\bibitem{QiuHuang} H. Qiu and X. Huang, On the fourth coefficient of the inverse of a real univalent meromorphic
function (in Chinese), \emph{J. Guangxi Univ. Nat. Sci. Ed.} (1985), no.~2, 29--38. Cited from its record in CNKI.

\bibitem{Ren78} F. Ren, a paper in \emph{Fudan Xuebao} (1978), no.~4, 93--96 (in Chinese), cited here from the
reference list of~\cite{Ren80}, which gives no title.

\bibitem{Ren80} F. Ren, Coefficients of inverses of meromorphic univalent functions, \emph{Kexue Tongbao
(English Ed.)} \textbf{25} (1980), 277--280. Chinese original: \emph{Kexue Tongbao} \textbf{25} (1980), no.~5,
193--195.

\bibitem{RenFudan} F. Ren, On the Springer conjecture for schlicht meromorphic functions, \emph{Fudan J. Nat. Sci.}
\textbf{19} (1980), 229--231. Cited from Zbl~0579.30017.

\bibitem{Schiffer} M. Schiffer, Sur un probl\`eme d'extr\'emum de la repr\'esentation conforme,
\emph{Bull. Soc. Math. France} \textbf{66} (1938), 48--55.

\bibitem{Schober77} G. Schober, Coefficients of inverses of meromorphic univalent functions,
\emph{Proc. Amer. Math. Soc.} \textbf{67} (1977), 111--116.

\bibitem{Schober79} G. Schober, Coefficients of inverses of univalent functions with quasiconformal extensions,
\emph{Kodai Math. J.} \textbf{2} (1979), 411--419.

\bibitem{Siejka86} H. Siejka, On meromorphic univalent functions omitting a disc, \emph{Israel J. Math.}
\textbf{54} (1986), 291--300.

\bibitem{Siejka87} H. Siejka, On estimating some initial inverse coefficients for meromorphic univalent functions
omitting a disc, \emph{Math. Scand.} \textbf{60} (1987), 229--238.

\bibitem{SiejkaTammi} H. Siejka and O. Tammi, On estimating the inverse coefficients for meromorphic univalent
functions omitting a disc, \emph{Ann. Acad. Sci. Fenn. Ser. A I Math.} \textbf{12} (1987), 85--93.

\bibitem{Springer} G. Springer, The coefficient problem for schlicht mappings of the exterior of the unit circle,
\emph{Trans. Amer. Math. Soc.} \textbf{70} (1951), 421--450.

\bibitem{Tammi88} O. Tammi, Some coefficient estimations in the class $\Sigma_b'$ of meromorphic univalent
functions, \emph{Ann. Acad. Sci. Fenn. Ser. A I Math.} \textbf{13} (1988), 125--136.

\bibitem{Tan} D. Tan, On the strengthened Grunsky inequality and the Springer conjecture for univalent functions
with real coefficients, \emph{Fudan J. Nat. Sci.} \textbf{22} (1983), 67--76. Cited from Zbl~0579.30020.

\bibitem{Tsao} A. Tsao, Disproof of a coefficient conjecture for meromorphic univalent functions,
\emph{Trans. Amer. Math. Soc.} \textbf{274} (1982), 783--796. Cited from its abstract.

\bibitem{Wang83} G. Wang, On the Springer conjecture for $N=13$ (in Chinese), \emph{Kexue Tongbao} \textbf{28}
(1983), 1278.

\bibitem{Wang90} G. Wang, Springer conjecture on $N=17$, \emph{Chinese Sci. Bull.} \textbf{35} (1990), 1843--1845.
Cited from Zbl~0735.30024 and from the Chinese announcement, \emph{Kexue Tongbao} \textbf{35} (1990), 318.

\bibitem{Wang92} G. Wang, A new result on the Springer's conjecture, \emph{Adv. Math. (Beijing)} \textbf{21} (1992), 197--201. Cited from Zbl~0781.30013.

\bibitem{Wang19} G. Wang, The Springer's conjecture and the Zalcman's conjecture is right on the fixed condition
(in Chinese), \emph{J. Minnan Normal Univ. Nat. Sci.} \textbf{32} (2019), no.~1, 1--9. Cited from its abstract in CNKI.

\bibitem{WangYang} G. Wang and S. Yang, On the Springer conjecture for $N=15$ (in Chinese), \emph{Kexue Tongbao}
\textbf{30} (1985), 558.

\bibitem{WangS} S. Wang, Conjecture of Springer on normalized univalent meromorphic functions (in Chinese),
\emph{J. Northeast Forestry Inst.} (1984), no.~2, 127--135. Cited from its abstract in CNKI.

\bibitem{XiaoWang} P. Xiao and G. Wang, On the Springer conjecture for univalent meromorphic functions (in Chinese),
\emph{J. Sichuan Normal Univ. Nat. Sci.} (1983), no.~2, 28--36. Cited from its record in CNKI.

\bibitem{Xiao} Z. Xiao, On the Springer conjecture for $N=12$ (in Chinese), \emph{Kexue Tongbao} \textbf{28}
(1983), 510.

\bibitem{XiaoZN} Z. Xiao, On Springer conjecture for $N=12$ (in Chinese), \emph{J. Central-South Inst. Min.
Metall.} (1983), no.~3, 100--104. Cited from its abstract in CNKI.

\bibitem{Yang} S. Yang, The proof of Springer's conjecture for $N=15$, \emph{J. Hunan Univ.} \textbf{11} (1984), no.~4, 122--131. Cited from its abstract in CNKI.

\bibitem{YangN16} S. Yang, On the Springer conjecture for $N=16$ (in Chinese), \emph{Kexue Tongbao} \textbf{29}
(1984), no.~23, 1471--1472.

\bibitem{Yao} B. Yao, On the Springer's conjecture of the coefficients of univalent meromorphic functions,
\emph{Chinese Ann. Math.} \textbf{3} (1982), 85--88. Cited from Zbl~0484.30014 and its abstract in CNKI.

\bibitem{Zou} Z. Zou, On the Springer's conjecture for $N=15$ (in Chinese), \emph{J. Huaihua Teachers College
Nat. Sci.} (1984), no.~1, 15--18. Cited from its abstract in CNKI.

\end{thebibliography}
}
\end{document}